\documentclass[aps,pra,reprint,amsmath,amssymb,nofootinbib,floatfix,superscriptaddress]{revtex4-2}
\usepackage{graphicx,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[nopatch=footnote]{microtype}
\usepackage[unicode,hidelinks,bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{RGB}{26,58,92}
\definecolor{sea}{RGB}{0,105,104}
\definecolor{rust}{RGB}{161,68,33}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\pe}{\preceq}
\newcommand{\geqop}{\succeq}
\newcommand{\TT}{\mathsf T}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{\widetilde H_2^{\uparrow}}
\newcommand{\acc}{p_{\mathrm{acc}}}
\newcommand{\sece}{\eps_{\rm sec}}
\newcommand{\core}{\eps_{\rm cor}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\rar}{\mathord{*}}
\newcommand{\shorthead}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcounter{diresult}
\newcounter{keylemma}
\newcounter{diprotocol}
\newcommand{\resulthead}[2]{\par\medskip\noindent
  \refstepcounter{diresult}\label{#1}\textbf{Theorem \thediresult.}\enspace
  \textit{#2.}\par\nobreak\smallskip\noindent\ignorespaces}
\newcommand{\lemmahead}[2]{\par\medskip\noindent
  \refstepcounter{keylemma}\label{#1}\textbf{Lemma \thekeylemma\ (#2).}\enspace\ignorespaces}
\newcommand{\corollaryhead}[2]{\par\medskip\noindent
  \refstepcounter{diresult}\label{#1}\textbf{Corollary \thediresult\ (#2).}\enspace\ignorespaces}
\newcommand{\papertitle}{Disproving the revised Peres conjecture by showing device independent secret key from bound entanglement}
\hypersetup{pdftitle={\papertitle},pdfsubject={Device-independent quantum key distribution}}
\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\smin}{s_{\min}}
\newcommand{\tmax}{t_{\max}}
\newcommand{\Ms}{\mathsf M}
\newcommand{\Ds}{\mathsf D}
\newcommand{\pid}[1]{p_{#1}^{\rm id}}
\newcommand{\pzero}{\pid{01}}
\newcommand{\pone}{\pid{11}}
\newcommand{\pA}{\pid{A}}
\newcommand{\pEQ}{p_{\rm eq}}
\newcommand{\HEC}{H_{\rm EC}}
\newcommand{\CEC}{C_{\rm EC}}
\newcommand{\FPA}{F_{\rm PA}}
\newcommand{\lsyn}{\ell_{\rm syn}}
\newcommand{\Aavg}[1]{\bar A_{#1}}
\begin{document}
\title{\papertitle}

\author{Peicun Lin}
\thanks{Equally contributed to this work.}
\affiliation{\mbox{College of Computer Science and Technology, National University of Defense Technology, Changsha 410073, China}}

\author{Baoning Zhi}
\thanks{Equally contributed to this work.}
\affiliation{\mbox{College of Computer Science and Technology, National University of Defense Technology, Changsha 410073, China}}

\author{Yunguang Han}
\email{hanyunguang@nuaa.edu.cn}
\affiliation{College of Computer Science and Technology, Nanjing University of Aeronautics and Astronautics, Nanjing 211106, P.~R.~China}

\author{Yifei Wang}
\affiliation{\mbox{Yuanpei College, Peking University, Beijing 100871, China}}

\author{Yi-Zheng Zhen}
\email{zhenyizheng@ustc.edu.cn}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale and School of Physical Sciences, University of Science and Technology of China, Hefei 230026, P.~R.~China}
\affiliation{Shanghai Research Center for Quantum Science and CAS Center for Excellence in Quantum Information and Quantum Physics, University of Science and Technology of China, Shanghai 201315, P.~R.~China}

\author{Anqi Huang}
\email{angelhuang.hn@gmail.com}
\affiliation{\mbox{College of Electronic Science and Technology, National University of Defense Technology, Changsha 410073, China}}

% Insert authors, affiliations and acknowledgments after approval.
\begin{abstract}
Although no singlets can be distilled from bound entangled states, some of these states yield a secret key when the devices are trusted. The revised Peres conjecture asserts that this possibility disappears in device-independent quantum key distribution. We disprove this conjecture by constructing a bound entangled state of two qutrits with positive partial transpose. Its Bell correlations certify a strictly positive asymptotic net key rate against sequential quantum attacks with memory. The same correlations exhibit a further separation. Every choice of a single key-generating setting on Alice's side gives zero net key rate when the remaining settings serve only as independent, fully public tests. Yet Alice and Bob can establish a shared secret if Alice chooses privately among three settings. This separation persists over an open set of Bell correlations.
\end{abstract}
\maketitle
\linespread{0.987}\selectfont

\section{Introduction}\label{intro}

Entanglement provides a common physical basis for quantum communication and quantum cryptography. Two distant observers who can distill singlets from a shared quantum state can also extract a secret key by measuring the singlets along a common axis~\cite{ekert}. The discovery of bound entanglement revealed that some entangled states cannot be converted into singlets by local operations and classical communication, even in the asymptotic limit~\cite{distil}. Nevertheless, certain bound entangled states contain distillable secret key~\cite{key,private}. This separation between entanglement distillation and secret-key distillation occurs already in systems of two qutrits~\cite{pgr}.

Bell experiments probe another consequence of entanglement~\cite{brunner}. Peres conjectured that bound entangled states always admit a local hidden-variable model~\cite{peres99}. The subsequent discovery of bound entangled states that violate Bell inequalities~\cite{vb,yo} established that Bell nonlocality can also survive the loss of distillable entanglement. Moreover, such violations can certify private randomness without requiring a characterization of the source or the measurement devices. Can the nonlocal correlations of a bound entangled state also certify a secret shared between two distant observers?

Device-independent quantum key distribution (DIQKD) provides the setting in which to address this question~\cite{acin,vaz,review,nadlinger}. Its security rests on the observed correlations and must hold for every quantum realization compatible with the experiment. A local explanation of the correlations would allow an eavesdropper to predetermine the measurement outcomes and retain a copy. Bell nonlocality is therefore necessary for device-independent secrecy. Establishing a shared secret requires more than certifying private randomness, however. Alice and Bob must agree on a common string, and the public communication required for agreement can remove all of an eavesdropper's uncertainty about that string. Indeed, some nonlocal correlations yield no secret key in broad classes of DIQKD protocols~\cite{farkas}, whereas others arbitrarily close to the local set can certify substantial key rates~\cite{weakkey,nearby}.

The difficulty is particularly pronounced for bound entangled states. Previous analyses of nonlocal states with positive partial transpose (PPT)~\cite{ppt} have identified substantial limitations on the achievable device-independent key rates~\cite{af,upper}. Motivated by these results, Arnon-Friedman and Leditzky proposed the revised Peres conjecture, according to which bound entangled states cannot yield a secret key through any DIQKD protocol~\cite{af}. In the same work, the authors defined the device-independent key capacity of a correlation for a prescribed pair of key-generating inputs and discussed extensions to multiple inputs. The conjecture itself places no such restriction on the choice of inputs.

Here we disprove the revised Peres conjecture. We construct a family of PPT entangled states of two qutrits and local measurements whose correlations yield a strictly positive asymptotic net key rate. Our security proof allows the devices to retain quantum memory and to update their joint state arbitrarily between successive rounds. The result holds throughout an open set of Bell correlations, each admitting a two-qutrit PPT realization.

For these same correlations, the choice of key-generating inputs determines whether any key can be certified. The limitation of a single setting extends beyond our construction. Suppose a Bell experiment admits a finite-dimensional PPT realization and all of Alice's measurements are binary. For each prescribed setting there is a realization of the entire experiment in which an eavesdropper knows Alice's outcome with certainty. Consequently, every protocol in which Alice uses a single prescribed setting for key generation and the remaining settings solely for independent, fully public tests has zero net key rate, even with arbitrary two-way public communication. The realization that makes one setting predictable may depend on the setting itself. This distinction, familiar from the certification of private randomness~\cite{dice,allinputs}, leaves open the possibility of extracting a secret key when Alice chooses privately among several settings.

Our protocol exploits precisely this possibility. One of Bob's measurements identifies rare rounds in which he can reliably predict Alice's outcome regardless of her choice of setting. Bob uses this information to reduce the public communication needed for agreement without announcing which rounds he can predict. In the ideal experiment, his other measurement identifies a setting for which one of Alice's outcomes is excluded. We show that this constraint limits the information that the eavesdropper can acquire about the entire retained string, even when the devices have memory and later public announcements reveal information about earlier rounds. The resulting advantage is sufficient to establish a shared secret at a positive rate.
\linespread{1}\selectfont
\section{Bell correlations from bound entanglement}\label{behaviour}
The two measurements on Bob's side serve complementary purposes. One should occasionally predict Alice's outcome with high confidence whichever setting she chooses. The other should identify a setting for which one outcome is excluded.

Alice chooses $X\in\{0,1,2\}$ uniformly and obtains $A\in\{0,1\}$. Bob chooses $Y\in\{\Ms,\Ds\}$ independently. For $Y=\Ms$ he obtains $B\in\{0,1\}$ and calls $B=1$ a \emph{mark}. For $Y=\Ds$ he obtains $B\in\{0,1,2\}$, a prediction of a setting for which $A=1$ is excluded. Write the Bell correlation as
\[
 P(a,b\mid x,y)=\Tr[\rho_{AB}(A_{a\mid x}\otimes B_{b\mid y})].
\]
Here $A_{a\mid x}$ and $B_{b\mid y}$ are local measurement effects. Averaging over the uniform input $X$, we write
\[
\begin{aligned}
 p_{ab}&=\Pr(A=a,B=b\mid Y=\Ms),\\
 p_A&=\Pr(A=1)=p_{10}+p_{11},\\
 \pEQ&=\Pr(A=1,B=X\mid Y=\Ds).
\end{aligned}
\]
The four probabilities entering the rate calculation are $p_{11},p_{01},p_{10}$ and $\pEQ$. The superscript $\mathrm{id}$ denotes the ideal realization. At each $X=i$ its conditional probabilities are
\begingroup
\setlength{\arraycolsep}{3.4pt}
\renewcommand{\arraystretch}{1.10}
\begin{equation}\label{data}
\begin{gathered}
\begin{array}{c|cc}
 \Ms & B=1 & B=0\\ \hline
 A=1 &\pone&\pid{10}\\
 A=0 &\pzero&\pid{00}
\end{array}
\quad
\begin{array}{c|cc}
 \Ds & B=i&B=j\ne i\\ \hline
 A=1 &0&\pA/2\\
 A=0 &1/3&1/3-\pA/2
\end{array}.
\end{gathered}
\end{equation}
\endgroup
The last column applies to each $j\ne i$. On $\Ms$ the two conditional probabilities of interest are
\[
 \begin{aligned}
 \Pr_{\rm id}(A=1\mid B=1,Y=\Ms)&=\frac{\pone}{\pone+\pzero},\\
 \Pr_{\rm id}(B=1\mid A=1,Y=\Ms)&=\frac{\pone}{\pA}.
 \end{aligned}
\]
For the source below, $0<t\le2^{-10}$ and $\pzero\ll\pone\ll\pA$. Almost every mark predicts $A=1$, yet almost every occurrence of $A=1$ goes unmarked. At $t=2^{-10}$ the probabilities are $0.99999714$ and $3.03\times10^{-13}$, respectively.

\shorthead{Bell inequality and local prediction bound.}
For general correlations, with no symmetry assumption, a Bell inequality for this scenario~\cite{vb,pironio,yo} reads
\begin{equation}\label{bell}
 I_{\rm B}=p_{11}-2p_{01}-3\pEQ\le0 .
\end{equation}
In a deterministic local strategy Bob's diagnostic answer is fixed. If Alice outputs 1 for at most two settings, then $p_{11}\le2p_{01}$. Otherwise $3\pEQ=1$. Convexity proves \eqref{bell}. With perfect exclusion ($\pEQ=0$), the local prediction probability on a mark is at most $2/3$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,>=Stealth]
\node[anchor=west] at (0,1.76) {(a) Alice's projectors};
\node[anchor=west] at (4.08,1.76) {(b) Exclusion on $\Ds$};
\coordinate (o) at (1.8,-.69);
\draw[ink!55,densely dashed,->] (o)--(1.8,1.29) node[right] {$p$};
\draw[ink!40] (1.8,.68) ellipse (1.26 and .41);
\draw[sea!55] (3.06,.68)--(1.17,1.035)--(1.17,.325)--cycle;
\draw[->,sea,line width=.93pt] (o)--(3.06,0.68) node[right] {$c_0$};
\draw[->,sea,line width=.93pt] (o)--(1.17,1.035) node[left] {$c_1$};
\draw[->,sea,line width=.93pt] (o)--(1.17,0.325) node[left] {$c_2$};
\fill[ink] (o) circle (1.3pt);
\node[ink] at (5.03,1.09) {$X\backslash B$};
\node at (5.94,1.09) {$0$};
\node at (5.03,0.54) {$0$};
\node[rust,fill=rust!10,minimum width=7.5mm,minimum height=5mm] at (5.94,0.54) {$0$};
\node[ink] at (5.94,-0.02) {$1/2$};
\node[ink] at (5.94,-0.58) {$1/2$};
\node at (6.76,1.09) {$1$};
\node at (5.03,-0.02) {$1$};
\node[ink] at (6.76,0.54) {$1/2$};
\node[rust,fill=rust!10,minimum width=7.5mm,minimum height=5mm] at (6.76,-0.02) {$0$};
\node[ink] at (6.76,-0.58) {$1/2$};
\node at (7.58,1.09) {$2$};
\node at (5.03,-0.58) {$2$};
\node[ink] at (7.58,0.54) {$1/2$};
\node[ink] at (7.58,-0.02) {$1/2$};
\node[rust,fill=rust!10,minimum width=7.5mm,minimum height=5mm] at (7.58,-0.58) {$0$};
\draw[ink!65] (5.51,1.34)--(5.51,-.87) (4.49,.83)--(7.98,.83);
\node[anchor=west] at (0,-1.35) {(c) Probability of $A=1$ conditional on a mark};
\draw[ink!30,line width=2pt] (.49,-1.93)--(7.72,-1.93);
\draw[ink,line width=2.3pt] (.49,-1.93)--(5.31,-1.93);
\draw[ink] (.49,-1.84)--(.49,-2.04) node[below] {$0$}
(5.31,-1.80)--(5.31,-2.04) node[below] {$2/3$}
(7.72,-1.84)--(7.72,-2.04) node[below] {$1$};
\node[ink] at (2.84,-2.29) {Local range};
\fill[sea] (7.72,-1.93) circle (2.5pt);
\draw[sea,<-] (7.59,-1.81)--(7.18,-1.60) node[left] {PPT};
\draw[ink!40] (.10,-2.62)--(8.02,-2.62);
\node[anchor=west] at (.03,-2.99) {Prediction $\Pr(A=1\mid B=1,Y=\Ms)$};
\node[anchor=east,sea] at (8.06,-2.99) {$0.99999714$};
\node[anchor=west] at (.03,-3.47) {Coverage $\Pr(B=1\mid A=1,Y=\Ms)$};
\node[anchor=east,sea] at (8.06,-3.47) {$3.03\times10^{-13}$};
\end{tikzpicture}
\caption{\label{fig:prediction}Prediction and exclusion for the ideal PPT source. (a) The projections of $c_i$ onto the plane normal to $p$ form a trine. The tilt is exaggerated. (b) Rows give the distribution of $B$ conditional on $X$ and $A=1$ on $\Ds$. (c) The diagonal zeros imply the local bound $2/3$. At $t=2^{-10}$ a mark predicts $A=1$ almost perfectly, yet only a tiny fraction of the $A=1$ events are marked.}
\end{figure}

\shorthead{Two-qutrit PPT realization.}
Let $\ket p=(\ket0+\ket1+\ket2)/\sqrt3$, $P=\proj p$, and $Q=I-P$. Bob uses $P$ for a mark and the coordinate basis for $\Ds$. Alice uses $C_i:=A_{1\mid i}=\proj{c_i}$ with
\begin{equation}\label{trine}
 \ket{c_i}=\frac{\ket p+\sqrt3\,tQ\ket i}{\sqrt{1+2t^2}},
 \quad 0<t\le2^{-10}.
\end{equation}
The vectors $Q\ket i$ have squared length $2/3$ and pairwise inner product $-1/3$ [Fig.~\ref{fig:prediction}(a)].

To keep the diagnostic zeros while bringing the three directions close together, start with a positive operator $G$ that annihilates $\ket{ii}$ for each $i$. Apply $L=Q+tP$ on Alice and normalize. Appendix~\ref{source} gives the rank-four operator $G$ and its relation to the Yu--Oh family~\cite{yo}. The filter defines the source $\rho_t$. The experiment itself requires only projective measurements. Its two relevant identities are
\begin{equation}\label{filter}
 \begin{aligned}
 L\ket{c_i}&=\frac{\sqrt3\,t}{\sqrt{1+2t^2}}\ket i,\\
 \rho_{A\mid B=1,Y=\Ms}&=\frac{P+t^2Q/2}{1+t^2}.
 \end{aligned}
\end{equation}
The first identity explains the zeros in \eqref{data}. The event $A=1,B=X$ on $\Ds$ probes the missing vector $\ket{ii}$ of $G$. The second explains the prediction. A mark prepares Alice's qutrit close to the common axis of the three directions $\ket{c_i}$. For the source parameter $r_G=t^4$ of Appendix~\ref{source}, the ratio of the transverse and axial eigenvalues on a mark is $r_G/(2t^2)$. It is of the same order as the squared tilt in \eqref{trine}.

The Born probabilities in \eqref{prob} give
\[
 \pA\sim\tfrac32 t^2,\quad \pone\sim\tfrac12 t^6,\quad
 \pzero\sim\tfrac32 t^8 .
\]
Here $\pone>2\pzero$ throughout the specified interval, so \eqref{bell} certifies entanglement. Yet $\rho_t^{T_B}=\rho_t$. Local operations and classical communication preserve PPT on each branch for any number of copies. A two-qubit PPT output has singlet overlap at most $1/2$, the largest eigenvalue of the partially transposed singlet projector. Thus the entanglement is bound.

\begin{figure*}[tbp]
\begin{minipage}{\linewidth}
\small
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{4pt}
\hrule height .6pt\vspace{4pt}
\refstepcounter{diprotocol}\label{protocol}
\textbf{Protocol \thediprotocol. Key generation with three private settings}\hfill
$N$ rounds, three authenticated messages
\par\textit{Public parameters.} Before round 1, fix $N$, the sampling parameters in \eqref{parameters}, the costs in \eqref{costs}, the thresholds $\smin,\tmax$, the saving $b_N$ and the key length $\ell$. Use \eqref{threshold} and \eqref{adjustable} for the general rate, or \eqref{lengths} for Theorem~\ref{thm:key}.\par
\textbf{1. Measurement phase.} In round $r$, Alice draws $X_r$ uniformly from $\{0,1,2\}$ and records the bit $A_r$. Bob chooses $Y_r=\Ms$ with probability $\beta$ and $Y_r=\Ds$ otherwise. He records $B_r$, a bit for $\Ms$ or a label in $\{0,1,2\}$ for $\Ds$. All inputs and processing coins are fresh and independent. Complete all $N$ rounds before communicating. We omit $r$ in single-round rules.

\textbf{2. Randomized selection (message 1).} On $\Ms$, Bob lists each mark with probability $\kappa/2$ and each unmarked position with probability $\kappa u^2/2$. He never lists a round measured on $\Ds$ and sends only the list $\mathcal L$.

\textbf{3. Sifting and raw-key generation.} For each round $r$ Alice determines a symbol $Z_r$ and, only for $\rar$, writes one bit.
\par
{\centering\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.14}\begin{tabular}{@{}lll@{}}
\toprule
Position & $A=0$ & $A=1$\\
\midrule
On $\mathcal L$ & $\rar$ and a fresh fair bit & With probability $d$, write $0$ ($\rar$). Otherwise discard ($-$)\\
Outside $\mathcal L$ & $\bot$ & With probability $\kappa/2$, report $X$. Otherwise remain silent ($\bot$)\\
\bottomrule
\end{tabular}\par}
\par
The six symbols mean retain ($\rar$), discard ($-$), report a setting ($0,1,2$), or remain silent ($\bot$). Let $\mathcal K=\{r_1<\cdots<r_k\}$ be the retained rounds and $\mathcal R$ the reported pairs $(r,X_r)$. The record $Z=(Z_1,\ldots,Z_N)$ is equivalent to $(\mathcal L,\mathcal K,\mathcal R)$. Alice's raw key $U=(U_1,\ldots,U_k)^{\TT}$ contains the bits written in rounds $r_1,\ldots,r_k$, in that order.

\textbf{4. Information reconciliation (message 2).} If $k<b_N$, Alice sends only an abort and Bob confirms it in message 3. Otherwise set $\lsyn=k-b_N$. Alice independently samples uniform binary Toeplitz matrices $\HEC$ and $\FPA$ of sizes $\lsyn\times k$ and $\ell\times k$. She sends $\mathcal K,\mathcal R$, both seeds and the syndrome $\CEC=\HEC U$ over $\mathbb F_2$. A zero-row matrix gives the empty string.

\textbf{5. Decoding and acceptance test (message 3).} Bob scores only the retained positions $\mathcal M=\{j:B_{r_j}=1\}$. Among discarded rounds $\mathcal L\setminus\mathcal K$, let $n_0,n_1$ count those with $B=0,1$, respectively. Let $n_D$ count reports on $\Ds$ with $B=X$. For $v\in\{0,1\}^k$ put
\[
 S(v)=\sum_{j\in\mathcal M}\ln[2p_{\rm dec}(v_j)],\qquad
 (p_{\rm dec}(0),p_{\rm dec}(1))=(3/4,1/4),\qquad
 T=n_0w_0+n_1w_1+n_Dw_D .
\]
Bob forms $\mathcal V=\{v\in\{0,1\}^k:\HEC v=\CEC,\ S(v)\ge\smin\}$. He accepts exactly when $T\le\tmax$ and $\mathcal V$ contains a unique candidate $\widehat U$. He ignores $\FPA$ and sends only the decision.

\textbf{6. Privacy amplification.} On acceptance Alice outputs $K_A=\FPA U$ and Bob outputs $K_B=\FPA \widehat U$. Otherwise they abort.
\par\vspace{5pt}\hrule height .6pt
\end{minipage}
\end{figure*}

\section{Key distribution with private measurement settings}\label{keygen}

Bob can reduce the information needed for reconciliation by predicting some of Alice's raw-key bits. Announcing the marked rounds would tell Eve where to use the same prediction. Instead, Bob mixes marked and unmarked rounds in the list $\mathcal L$. In Protocol~\ref{protocol}, a star in the sifting record $Z$ can arise in two ways. For $A=0$ on the list, Alice always writes a fresh fair bit. For $A=1$ she keeps the round with probability $d=\pzero/\pone$ and writes zero if she keeps it. On a marked round in the ideal experiment these two sources have equal weights, $d\pone=\pzero$. Hence
\begin{equation}\label{bias}
 \Pr_{\rm id}(U_j=0\mid B_{r_j}=1, k\ge j)
 =\frac{d\pone+\pzero/2}{d\pone+\pzero}=\frac34 ,
\end{equation}
where $r_j$ denotes the round of the $j$th retained bit. Fair bits alone give Bob no predictive advantage, while keeping only rounds with $A=1$ produces a string of zeros. The mixture gives Bob a bias on positions he can identify without Alice announcing which rule produced each bit.

Secret settings~\cite{rahaman}, multiple generation bases~\cite{random} and randomized postselection~\cite{xu} have all been used in DIQKD. Here Bob guides the selection without disclosing which retained positions he can predict. He checks the exclusion in \eqref{data} using Alice's reports from outside the list. A reported setting is useful for this check only if Bob chose $\Ds$.

\shorthead{Security model.}
Alice and Bob trust their classical processors and independent private coins. Public communication is authenticated. Eve may prepare any joint state of both devices and her system in finite dimensions, with no common dimension bound. In every round the inputs are fresh, mutually independent and independent of the past, the devices and Eve. Each device receives only its own input and acts locally until both answers are fixed. Between rounds the devices may update a joint quantum memory arbitrarily, including records of past inputs and outputs. They receive no feedback from the classical processing, remain isolated from Eve and are never handed to her. Eve can keep a purification and postpone her measurement until all communication is over.

\shorthead{Protocol parameters.}
For a fixed $t$ in \eqref{trine} take $\pzero$ from \eqref{prob} and set
\begin{equation}\label{parameters}
 \begin{aligned}
 d&=\frac{t^2(3+t^2)}{1+t^4},&
 u&=t^{3/2},\\
 \beta&=1/3,&\kappa&=\pzero/15360 .
 \end{aligned}
\end{equation}
Write $w_j=-2\ln(1-\zeta_j)$ for $j=0,1,D$, with
\begin{equation}\label{costs}
 \zeta_0=\frac{2d^2}{1-d},\quad
 \zeta_1=\frac{5d^2}{6u(1-d)},\quad
 \zeta_D=3u .
\end{equation}
Scores and costs are in nats. Entropies and word lengths are in bits. Before the experiment choose a lower bound $g_*$ on the honest mean score and an upper bound $F_*$ on the honest mean cost in units of $\kappa\beta$ per round, and positive tolerances $\delta_S,\delta_T$ in nats per round. Set
\begin{equation}\label{threshold}
 \begin{aligned}
 \smin&=N(\kappa\beta g_*-\delta_S),\\
 \tmax&=N(\kappa\beta F_*+\delta_T).
 \end{aligned}
\end{equation}
Fix the saving $b_N$ and key length $\ell$ before sampling.

\subsection*{Main results}

\resulthead{thm:key}{Secret key from bound entanglement}
For each $0<t\le2^{-10}$, the Bell correlations of the two-qutrit PPT state $\rho_t$ in Sec.~\ref{behaviour} certify a positive asymptotic net key rate under Protocol~\ref{protocol} with \eqref{fixedsetting} and \eqref{lengths},
\begin{equation}\label{rate}
 R_t=\frac{\kappa\beta\pzero}{256}>0 .
\end{equation}
The rate is measured in bits per initial round after deducting authentication costs. The acceptance-weighted correctness and secrecy errors vanish uniformly over the sequential quantum strategies specified above. For independent repetitions of the measurements in Sec.~\ref{behaviour} and reliable delivery, the same parameters give acceptance tending to one uniformly over
\begin{equation}\label{noise}
 \rho_{t,\nu}=(1-\nu)\rho_t+\nu I_9/9,\qquad
 0\le\nu\le \pzero .
\end{equation}

\resulthead{thm:fixed}{Zero rate for a fixed key-generating setting}
Consider a finite Bell experiment with a finite-dimensional PPT realization. Suppose all of Alice's measurements are binary. Bob's measurements are arbitrary. For each prescribed setting $i_0$ there is a realization of the entire table in which Eve knows Alice's answer at $i_0$ with certainty. If Alice draws private measurement data only from $i_0$ and uses the remaining settings solely for independent, fully public tests, the net key rate is zero even with private coins and interactive public discussion.

\shorthead{Separation for the same Bell correlations.}
For each table in Theorem~\ref{thm:key}, every fixed choice of $i_0$ gives zero rate under the test conditions of Theorem~\ref{thm:fixed}. When Alice chooses privately among three settings, Protocol~\ref{protocol} achieves \eqref{rate}.

The realization in Theorem~\ref{thm:fixed} may depend on $i_0$. For each $i\ne i_0$, the pair $(i_0,i)$ admits a joint refinement of Bob's conditional states with the same marginal at $i_0$ (Appendix~\ref{supp:A}). Protocol~\ref{protocol} requires one realization to account for the raw key across all three settings.

Applying Theorem~\ref{thm:fixed} also with the parties exchanged shows that positive key from a fixed pair under these test assumptions requires a nonbinary measurement somewhere on each side, possibly in testing alone.

\begin{figure}[tb]
\centering
{\footnotesize\setlength{\tabcolsep}{2.2pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\columnwidth}{@{\extracolsep{\fill}}llcccccc@{}}
\toprule
\multicolumn{2}{@{}l}{(a) Round $r$}&1&2&3&4&5&6\\
\midrule
Alice & $A_r$ & 1&0&0&1&1&0\\
 & Raw bit & 0 & fair & fair &&&\\
\midrule
\textcolor{sea}{Public} & $Z_r$ & $\rar$&$\rar$&$\rar$&$-$&$2$&$\bot$\\
\midrule
Bob & $Y_r$ & $\Ms$&$\Ms$&$\Ms$&$\Ms$&$\Ds$&$\Ds$\\
 & $B_r$ & 1&1&0&1&\textcolor{rust}{\textbf{2}}&1\\
 & Scored & yes&yes&no&no&no&no\\
 & Cost & 0&0&0&$w_1$&\textcolor{rust}{$w_D$}&0\\
\bottomrule
\end{tabular*}
\par\medskip
\begin{tabular*}{\columnwidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
(b) Round 5 & Public report & Total cost $T$\\
\midrule
$B_5=2$ (match) & $Z_5=2$ & $w_1+w_D$\\
$B_5=1$ (no match) & $Z_5=2$ & $w_1$\\
\bottomrule
\end{tabular*}\par}
\caption{\label{fig:record}Public sifting record and private cost. (a) Each star produces one bit. Blank entries produce none. Bob scores the first two bits. (b) Changing only $B_5$ leaves $Z$, $U$ and every $S(v)$ unchanged but can change the acceptance decision. The two histories illustrate the protocol rules without assuming ideal correlations.}
\end{figure}

\shorthead{Public and private information after sifting.}
After a nonabort reply, anyone can reconstruct $Z$ from the first two messages. The record identifies every discarded list entry as an instance of $A=1$. A report reveals a setting and $A=1$, but can come from either $\Ms$ or $\Ds$. For an unlisted round, the list does not tell Alice which measurement Bob made. If $k<b_N$, we use the intended $Z$ in the proof even though Alice sends only an abort.

The two histories in Fig.~\ref{fig:record}(b) have the same record and raw key but different costs. They can also leave Eve in different states. We therefore weight each history by its own cost before combining them.

\section{Information reconciliation and secrecy}\label{intuition}

\subsection{Information reconciliation}
Bob's predictions limit how many of the $k$ check bits Alice can save. Secrecy sets a lower limit on the same saving. We derive the two limits separately.

Bob assigns probability $p_{\rm dec}(v_j)$ to a candidate bit on a retained mark and $1/2$ elsewhere. The resulting probability for the word is $2^{-k}e^{S(v)}$. Normalization gives
\begin{equation}\label{count}
 \sum_v e^{S(v)}=2^k,\qquad
 \#\{v:S(v)\ge\smin\}\le 2^k e^{-\smin}.
\end{equation}
A syndrome of $k-b_N$ bits can thus single out a high-scoring word with small collision probability when $b_N\ln 2$ lies sufficiently far below $\smin$. Each bit saved in this way also reduces the public leakage bound by one bit.

Combining the correctness and secrecy bounds of Sec.~\ref{security}, both errors vanish when the two gaps in
\begin{equation}\label{interval}
 \ell+\frac{\tmax+2N\gamma}{\ln 2}<b_N<\frac{\smin}{\ln 2}
\end{equation}
grow without bound. All three expressions are in bits. Here $\gamma=O(\kappa^2)$ is the memory correction per round defined in \eqref{accepted}. The left inequality requires that the saving cover this correction, the allowed cost $\tmax$ for the whole string and the final key. The right inequality ensures reliable decoding.

In the ideal experiment a retained mark contributes $1-h_2(1/4)\simeq0.189$ bits on average to $S(U)/\ln2$, where $h_2$ denotes binary entropy. Its frequency per initial round is $\kappa\beta(d\pone+\pzero)/2=\kappa\beta\pzero$. Among retained bits the fraction carrying a mark is
\begin{equation}\label{fraction}
 \alpha=\frac{2\pzero}{2\pzero+u^2(\pid{00}+d\pid{10})}\sim3t^5 .
\end{equation}
At $t=2^{-10}$ Bob scores about one in $3.75\times10^{14}$ retained bits. Eve can use the entire string.

\shorthead{Mean score and cost.}
Let $\kappa\beta g$ and $\kappa\beta F$ denote the one-round means of the true score and the cost before acceptance. From Protocol~\ref{protocol},
\begin{equation}\label{gf}
 \begin{aligned}
 g&=\tfrac12 d p_{11}\ln(3/2)+\tfrac14 p_{01}\ln(3/4),\\
 F&=\tfrac{1-d}{2}\big[u^2p_{10}w_0+p_{11}w_1\big]+\pEQ w_D .
 \end{aligned}
\end{equation}
On a mark the fixed zero scores $\ln(3/2)$ and a fair bit scores $\ln(3/4)/2$ on average. A discarded entry has $A=1$, so its frequency controls the frequency of fixed zeros through the known odds $d/(1-d)$. These are branch probabilities. Actual counts fluctuate. The last term in $F$ tests imperfect exclusion. Its coefficient uses $(1-\beta)/2=\beta$.

The Bell inequality uses three of these four probabilities. The remaining term in $F$, proportional to $p_{10}$, is nonnegative. With $c_t=d\ln(3/2)/2$, we have $\ln(4/3)/4>2c_t$ and $w_D\ge6u>3c_t$. Hence
\begin{equation}\label{bellcheck}
 g-F\le c_t I_{\rm B}.
\end{equation}
Thus $g-F>0$ requires a Bell violation. Even with perfect exclusion, a violation alone does not ensure a positive balance. A deterministic local model can attain $p_{11}=2p_{01}>0$ with $\pEQ=0$ by marking always and outputting 1 at exactly two settings, with the third named on $\Ds$. Its score is strictly negative. Adding a sufficiently small fraction of the ideal table gives $I_{\rm B}>0$ while keeping $g<0$. This comparison concerns the present score, leaving other protocols unrestricted.

\subsection{Constraints on Eve's information}\label{scalar}

First assume $\pEQ=0$ and fix a measurement by Eve for the retention symbol $\rar$. It acts on a separate system, so it can be applied before sifting. In every resulting subensemble of positive probability the diagnostic coincidences still vanish. Conditioning on Bob's mark does not permit the same inference. His two measurements need not commute.

For general measurements let $P_b=B_{b\mid\Ms}$ and $D_i=B_{i\mid\Ds}$. We suppress tensor products between laboratories. Define
\begin{equation}\label{obs}
 \begin{aligned}
 \Aavg a&=\tfrac13\sum_i A_{a\mid i},&\Aavg0&=I-\Aavg1,\\
 K_{\rm eq}&=\sum_i A_{1\mid i}D_i,&M_\theta&=P_1+\theta P_0 .
 \end{aligned}
\end{equation}
Here $\theta\in[0,1]$ is a scalar weight. The average of $K_{\rm eq}$ in the original state is $3\pEQ$. Since $0\pe I-K_{\rm eq}=\sum_iA_{0\mid i}D_i\pe3\Aavg0$, the effect $I-K_{\rm eq}$ fixes a purification of the conditional state. Cauchy--Schwarz in the positive form $I-K_{\rm eq}$ gives
\begin{equation}\label{simple}
 \begin{aligned}
 3\avg{\Aavg0M_{u^2}}&\ge \avg{M_u(I-K_{\rm eq})M_u}\\
 &\ge \avg{M_u}^2=[u+(1-u)\avg{P_1}]^2 .
 \end{aligned}
\end{equation}
We used $[\Aavg0,M_u]=0$ and $M_u^2\pe M_{u^2}$, which follows from $P_1^2\pe P_1$.

For $r_M=\avg{M_{u^2}}$, the last square is $(r_M+u)^2/(1+u)^2\ge3ur_M$. Thus at least a fraction $u$ of listed positions in this subensemble have $A=0$. All are kept, whereas a round with $A=1$ is kept with probability $d$. The bias toward zero is at most $d/(2u)$. Applying this worst bias to every retained bit gives the classical entropy deficit bound $1-h_2(1/2+d/(2u))=O(t)$. Bob saves only $O(t^5)$ bits per retained position. The worst-case estimate loses the rarity of the fixed zeros. To compare with Bob's saving we must retain their weight.

\shorthead{Collision probability and the cost of bias.}
Put $x_j=\avg{\Aavg1 P_j}$. In units of $\kappa\beta/2$, the weights of the fair bit and fixed zero are
\[
 a=\avg{\Aavg0M_{u^2}},\qquad b=d(u^2x_0+x_1).
\]
For $\varpi=a+b$, the values of the written bit carry weights $(\varpi+b)/2$ and $(\varpi-b)/2$. Their Euclidean norm times $\sqrt2$ equals $\varpi$ for a fair bit and $\sqrt{\varpi^2+b^2}$ in general. The excess obeys
\begin{equation}\label{excess}
 \sqrt{\varpi^2+b^2}-\varpi
 =\frac{b^2}{\sqrt{\varpi^2+b^2}+\varpi}\le\frac{b^2}{2a}.
\end{equation}
To express it in terms of discards, take $\bar b=\avg{P_1}$, $m_0=u^2/4$ and $m_1=3u/5$. Since $x_0\le1$, $x_1\le \bar b$ and $u\le1/10$, \eqref{simple} yields
\[
 3a\ge u^2+2u(1-u)\bar b\ge3(m_0x_0+m_1x_1).
\]
Weighted Cauchy--Schwarz now gives
\begin{equation}\label{charge}
 \begin{aligned}
 \frac{b^2}{2a}
 &\le\frac{d^2}{2}\left(\frac{u^4x_0}{m_0}+\frac{x_1}{m_1}\right)\\
 &=d^2\left(2u^2x_0+\frac{5x_1}{6u}\right)\\
 &=(1-d)(u^2x_0\zeta_0+x_1\zeta_1).
 \end{aligned}
\end{equation}
The coefficients of $\zeta_0,\zeta_1$ in the last line are exactly the weights of the two kinds of discards. Multiplying each discarded contribution by $e^{-w_j/2}=1-\zeta_j$ compensates for the excess. Logarithms make the costs additive. When exclusion is imperfect, matching reports contribute $2u\avg{K_{\rm eq}}$ in the same units (Appendix~\ref{imperfect}). Section~\ref{security} keeps Eve's full quantum system throughout.

\subsection{Single-round entropy balance}

Use $d\pone=\pzero$ in \eqref{gf} and let $g_0,F_0$ refer to the ideal table. The one-round balance in bits per initial round factors as
\begin{equation}\label{scale}
 \frac{\kappa\beta(g_0-F_0)}{\ln2}
 =\underbrace{\kappa\beta\pzero}_{\text{retained marks}}
 \left[1-h_2(\tfrac14)-\frac{F_0}{\pzero\ln2}\right].
\end{equation}
The bracket compares the saving on one retained mark with the cost of the \emph{entire string} divided by the expected number of such marks. Bob keeps their locations private. At $t=2^{-10}$ the two terms give $0.18872-0.13807\simeq0.05065$ bits. The fixed code in Theorem~\ref{thm:key} extracts $1/256$ bit per expected retained mark after allowing for noise, memory and the margins in \eqref{interval}.

The unmarked and marked discards contribute terms of orders $u^2/t^2$ and $t^2/u$ to $F_0/\pzero$, respectively (Appendix~\ref{margins}). Reducing $u$ suppresses the first and increases the second. The cross term in \eqref{simple} makes $m_1$ of order $u$. A coefficient of order $u^2$ would instead give $t^2/u^2$, incompatible with $u\ll t$. We can therefore take $t^2\ll u\ll t$. The choice $u=t^{3/2}$ gives $F_0/\pzero=O(\sqrt t)$.

For one round, let $U_{\rm s}$ be the bit or the empty word, $Z_{\rm s}$ the public sifting symbol and $B_{\rm cl}$ Bob's input, outcome and listing decision. The Devetak--Winter difference~\cite{dw} after sifting satisfies
\begin{equation}\label{dwbal}
 \begin{aligned}
 &H(U_{\rm s}|E Z_{\rm s})-H(U_{\rm s}|B_{\rm cl} Z_{\rm s})\\
 &\hspace{18mm}\ge\frac{\kappa\beta}{\ln2}(g-F).
 \end{aligned}
\end{equation}
Appendix~\ref{entropy} proves \eqref{dwbal} for quantum side information. The inequality concerns a single round. With memory, a later report can change the secrecy of a bit already written.

\section{Security against sequential quantum attacks}\label{security}

Consider two rounds. Alice's device sets $A_1=1$ exactly when $X_1=0$ and $A_2=1$ exactly when $A_1=1$ and $X_2=0$. Bob returns $B=1$ on either input. There are no diagnostic matches. If the first round is retained and the second reports setting 0, the first bit is certainly zero. The report implies $A_2=1$, hence $A_1=1$. Delaying all announcements until the end does not prevent this inference. The example need not pass the protocol.

This issue arises whenever a device can carry memory across postselected rounds~\cite{memory,postattack}. Entropy accumulation controls sequential processes under specified conditions~\cite{eat,geat}. Treating each new report directly as an update of Eve's side information would require checking a nonsignalling condition on that update. Here a report can depend on a stored outcome. Related chain rules account for leakage~\cite{leakage}. We instead bound the secrecy of the entire word, including the effect of later reports on earlier bits.

\subsection{Security criteria and collision entropy}

First assume reliable authenticated delivery. Let $\Omega$ be acceptance and $\acc=\Pr(\Omega)$. Write $\rho^\Omega$ for the accepted block of trace $\acc$ and $\rho_{|\Omega}$ for its normalization when $\acc>0$. The length $k$ is known from $Z$. Words of different lengths occupy disjoint classical sectors. Let $\mathcal T=(Z,\HEC,\CEC,\FPA,\text{decision})$ be the accepted transcript and $\pi_\ell$ the uniform state on $\ell$ bits. The correctness and secrecy errors are~\cite{security}
\begin{equation}\label{errors}
 \begin{aligned}
 \core&=\Pr(\Omega,K_A\ne K_B),\\
 \sece&=\tfrac12\|\rho^\Omega_{K_A\mathcal T E}
       -\pi_\ell\otimes\rho^\Omega_{\mathcal T E}\|_1 .
 \end{aligned}
\end{equation}
Replacing Bob's output by Alice's on accepted paths costs at most $\core$. The sum of the two errors bounds the distance to an ideal shared key with the same probability of acceptance. Appendix~\ref{deliver} includes missing messages and authentication.

For secrecy we must control the word after revealing the syndrome and conditioning on acceptance. Acceptance may favor histories in which Eve knows more. The following bound keeps the probability of acceptance explicit.
\lemmahead{lem:accept}{Secrecy of the sifted raw key}
For every allowed strategy with $\acc>0$, the optimized sandwiched conditional collision entropy satisfies
\begin{equation}\label{accepted}
 \begin{aligned}
 \acc\,2^{-\HH(U\mid Z\HEC\CEC E)_{\rho_{|\Omega}}/2}
 &\le 2^{-b_N/2}e^{\tmax/2+N\gamma},\\
 \gamma&=\frac{\kappa}{1+\kappa}\ln(1+5\kappa/6).
 \end{aligned}
\end{equation}
At $\acc=0$ the accepted block vanishes. In bits, the saving $b_N$ must cover $\tmax/\ln2$ for the accepted cost and $2N\gamma/\ln2$ for memory. Privacy amplification converts the remaining saving into key as in \eqref{interval}.

\shorthead{Contributions to the secrecy bound.}
Three factors enter \eqref{accepted}. For a word of length $k$, the syndrome partitions the possible words into at most $2^{k-b_N}$ classes. Bounding the sum over classes by Cauchy--Schwarz introduces the square root of this number. Including a factor $2^{k/2}$ in the quantity we track leaves a net factor $2^{-b_N/2}$ at decoding. With this normalization, appending an independent fair bit leaves the quantity unchanged.

Next, we weight each history by $e^{-T/2}$. Restoring its original weight on acceptance costs at most $e^{\tmax/2}$. It remains to control the effect of memory. We will obtain the last factor, $e^{N\gamma}$, by bounding the weighted quantity for every possible selection on the remaining devices.

\begin{table}[!htbp]
\caption{\label{tab:symbols}Sifting outcomes in the recursion. Each nonsilent outcome requires a setting of probability $1/3$ and sampling with probability at most $\kappa/2$. Only $\rar$ increases the length of the raw key. The weights $\lambda_c$ enter the operator Jensen bound.}
\centering\footnotesize
\begin{tabular*}{\columnwidth}{@{\extracolsep{\fill}}llccc@{}}
\toprule
Symbol $c$ & Event & Bit added & Cost & $\lambda_c$\\
\midrule
$\rar$ & Retention & Yes & $0$ & $\kappa/6$\\
$-$ & Discard & No & $w_B$ & $\kappa/6$\\
$0,1,2$ & Report & No & $w_D$ or $0$ & $\kappa/6$\\
$\bot$ & Silence & No & $0$ & $1$\\
\bottomrule
\end{tabular*}
\par\smallskip\raggedright A report costs $w_D$ exactly when $Y=\Ds$ and $B=X$.
\end{table}

\subsection{Collision bound for the sifted raw key}\label{memory}

We first specify how to measure the departure of a word from uniformity in the presence of Eve. For a family of positive blocks $\mathsf Q=(\mathsf Q_v)_v$ on her system, indexed by words $v$, define
\begin{equation}\label{chi}
 \chi(\mathsf Q)=
 \inf_{\substack{\sigma>0\\ \Tr\sigma=1}}
 \left(\sum_v\|\sigma^{-1/4}\mathsf Q_v\sigma^{-1/4}\|_2^2\right)^{1/2},
\end{equation}
where $\|X\|_2^2=\Tr X^\dagger X$. For total mass $a>0$ this equals $a\,2^{-\HH(U|E)_{\mathsf Q/a}/2}$. All words within the same public record share a reference state $\sigma$. With an additional classical conditioning label we sum $\chi$ over the label (Appendix~\ref{detail}).

A history specifies the inputs, outputs and sifting coins. Because the devices receive no feedback we may draw the coins after each measurement, while delaying communication until the end. Histories with the same public record $z$ and raw key $v$ can have different costs $T$ [Fig.~\ref{fig:record}(b)]. Let $\omega_{zv}^{(n)}$ be their joint block on the devices $\cD_n$ and Eve after $n$ rounds, weighting each history by its own $e^{-T/2}$ before summing. We write $\varrho_n$ for the physical device marginal, summed over all histories \emph{without} the discount.

Consider now a later report, such as the one that revealed the first bit in the two-round example. Its probability can depend on the history stored in $\cD_n$. Pulling the report back through the later operations gives an effect $0\pe V\pe I$ on that memory (Appendix~\ref{detail}). The same effect acts on every block, but its expectation can vary from one history to another. We allow any such $V$. With $k(z)$ the number of retained bits so far, put
\begin{equation}\label{potential}
 \begin{aligned}
 \mathcal E_{zv}^{(n)}(V)&=\Tr_{\cD_n}[(V\otimes I_E)\omega_{zv}^{(n)}],\\
 \Xi_z(V)&=2^{k(z)/2}\chi\big((\mathcal E_{zv}^{(n)}(V))_v\big),\\
 \cC_n(V)&=\sum_{|z|=n}\Xi_z(V).
 \end{aligned}
\end{equation}
With trivial Eve a record of unit mass and word probabilities $p_v$ contributes $\sqrt{2^k\sum_v p_v^2}$. The value is one for a uniform word and $2^{k/2}$ for a deterministic word.

\shorthead{Collision bound under a future selection.}
The next public symbol can select earlier histories. A bound for $V=I$ alone cannot be iterated, and even multiplying it by the selection probability $\Tr\varrho_n V$ fails in one round [Eq.~\eqref{failure}]. We prove the following bound directly for the sum in \eqref{potential}, with $s=1+\kappa$ and $\gamma$ from \eqref{accepted},

\begin{equation}\label{induct}
 \cC_n(V)\le e^{n\gamma}(\Tr\varrho_n V^s)^{1/s}
 \quad(0\pe V\pe I).
\end{equation}
At fixed probability $p$, the moment factor is $p$ for uniform thinning $V=pI$ and $p^{1/s}$ for a projection. The latter can select precisely the histories in which earlier bits are predictable. Order two in \eqref{chi} measures the bias of the raw key. The order $s$ controls the selection on the memory.

\shorthead{Collision cost of a retained bit.}
Only the symbol $\rar$ appends a bit. For a fixed old word, take Eve's blocks $\mathsf Q_{\rm f},\mathsf Q_{\rm z}$ for a fair bit and a fixed zero, after congruence by the common $\sigma^{-1/4}$. Put $P'=\mathsf Q_{\rm f}+\mathsf Q_{\rm z}$. The two new blocks are $(P'\pm \mathsf Q_{\rm z})/2$. The length correction gives
\begin{equation}\label{par}
 2\sum_{\pm}\left\|\frac{P'\pm \mathsf Q_{\rm z}}{2}\right\|_2^2
   =\|P'\|_2^2+\|\mathsf Q_{\rm z}\|_2^2 .
\end{equation}
The first term is the contribution after forgetting the new bit. As in \eqref{excess}, the bias enters only through the second square. The identity holds for noncommuting blocks. Lemma~\ref{lem:bit} in Appendix~\ref{writebit} bounds both squares using a single effect on the earlier memory.

\shorthead{Single-round recursion.}
Let $\mathsf K_\xi$ be the Kraus operator for one physical outcome $\xi$ (inputs, outputs and internal indices), including the square root of the input probability and the memory update. The update may be controlled by the stored history. Since the devices receive no sifting feedback, one instrument acts on all old blocks. Its Heisenberg map satisfies
\[
 [O]=\sum_\xi\mathsf K_\xi^\dagger O\mathsf K_\xi,\qquad
 \Tr\varrho_n[O]=\Tr\varrho_{n+1}O.
\]
Write $c$ for the next public symbol and $zc$ for the extended record. Silence can occur for any inputs. Each other symbol requires a particular input and a sampling coin (Table~\ref{tab:symbols}). This gives the weights
\[
 \lambda_\bot=1,\qquad \lambda_c=\kappa/6\quad(c\ne\bot).
\]

For each effect $V$ after this round, we seek six effects $\Gamma_c$ on the earlier memory, independent of the public record $z$. They must satisfy
\begin{equation}\label{advance}
 \begin{aligned}
 \Xi_{zc}(V)&\le \Xi_z(\Gamma_c),\\
 \sum_c\lambda_c^{1-s}\Gamma_c^s&=[V^s].
 \end{aligned}
\end{equation}
The first line transfers the collision bound to the preceding round. The second fixes the sum of the powers of the effects. The effects themselves need not sum to $I$.

\shorthead{Measurement condition for the recursion.}
For each $c\ne\rar$ the word is unchanged. Pulling back $V$ with the corresponding probability and discount gives equality in the first line of \eqref{advance}. The second line then fixes the only remaining effect through
\[
 \lambda_{\rar}^{1-s}\Gamma_{\rar}^s
 =[V^s]-\sum_{c\ne\rar}\lambda_c^{1-s}\Gamma_c^s .
\]
The problem is to show that this remainder is positive and its scaled root controls both terms of \eqref{par}.

A measurement inequality averaged over outcomes cannot be applied directly here. The factor $\mathsf K_\xi^\dagger V^s\mathsf K_\xi$ can give more weight to precisely those outcomes with a large bias. Appendix~\ref{step} uses the high probability of silence to compensate the excess \emph{for each outcome} before summation. It changes the Jensen weight of silence from $1$ to $1+\delta_\xi$ in the bias coordinate alone. This leaves all physical probabilities unchanged.

For $Y=\Ms$ and $B=b$, the correction is $-e_b/3$ for $A=0$ and $m_b/2$ for $A=1$, where $(e_0,e_1)=(u^2,1)$. For $Y=\Ds$ it is $-u$ when $A=1$ and $B=X$ and zero otherwise. The new weights are admissible if their mean correction is nonpositive, a condition independent of $V$. For $M_{\rm bias}=m_0P_0+m_1P_1$ with $m_b$ from \eqref{charge}, the mean correction is [Eq.~\eqref{averagecorrection}]
\[
\begin{aligned}
 &\sum_\xi\delta_\xi\mathsf K_\xi^\dagger\mathsf K_\xi\\
 &\quad=-\tfrac19\big(\Aavg0 M_{u^2}+2uK_{\rm eq}
                   -\tfrac32\Aavg1 M_{\rm bias}\big).
\end{aligned}
\]
Hence \eqref{advance} follows if the measurement effects satisfy
\begin{equation}\label{constraint}
 \Aavg0M_{u^2}+2uK_{\rm eq}\geqop\tfrac32 \Aavg1 M_{\rm bias}.
\end{equation}
The two terms on the left come from $A=0$ on $\Ms$ and a diagnostic match on $\Ds$. They compensate the bias from $A=1$ on $\Ms$. Appendix~\ref{measure} proves \eqref{constraint} by bounding the error of discriminating two overlapping vectors. Together with the outcome-by-outcome estimate \eqref{delta}, this proves the operator bound of Lemma~\ref{lem:step} and hence \eqref{advance}.

\shorthead{Induction over the measurement rounds.}
At $n=0$, $\cC_0(V)=\Tr\varrho_0 V$ by the single-block identity in Appendix~\ref{detail}. Scalar Jensen gives \eqref{induct}. Summing the first line of \eqref{advance} over $z$ and applying the induction hypothesis to each $\Gamma_c$ gives
\begin{equation}\label{propagate}
 \begin{aligned}
 \cC_{n+1}(V)&\le\sum_c \cC_n(\Gamma_c)\\
 &\le e^{n\gamma}\sum_c(\Tr\varrho_n\Gamma_c^s)^{1/s}.
 \end{aligned}
\end{equation}
Write $\Lambda=\sum_c\lambda_c=1+5\kappa/6$. Weighted H\"older over the six symbols and the second line of \eqref{advance} yield
\begin{equation}\label{holder}
 \begin{aligned}
 &\sum_c(\Tr\varrho_n\Gamma_c^s)^{1/s}\\
 &\quad\le\Lambda^{1-1/s}
       \Big(\Tr\varrho_n\sum_c\lambda_c^{1-s}\Gamma_c^s\Big)^{1/s}\\
 &\quad=e^\gamma(\Tr\varrho_{n+1}V^s)^{1/s}.
 \end{aligned}
\end{equation}
This proves \eqref{induct}. Both $\ln\Lambda$ and $1-1/s$ are of order $\kappa$, so their product $\gamma$ is of order $\kappa^2$. Taking $s=2$ would instead give a penalty of order $\kappa$, too large compared with the gain of order $\kappa\pzero$.

\subsection{Correctness and secrecy}\label{finalkey}

At $V=I$, \eqref{induct} gives $\cC_N(I)\le e^{N\gamma}$. Restoring the discount on accepted paths costs at most $e^{\tmax/2}$. Splitting words by syndrome costs a factor $2^{(k-b_N)/2}$, which combines with the length correction in \eqref{potential} to leave $2^{-b_N/2}$. Summing over accepted blocks proves Lemma~\ref{lem:accept} (Appendix~\ref{acceptproof}).

Distinct words collide under a uniform $m$-row Toeplitz matrix $(h_{i-j})$ with probability $2^{-m}$~\cite{cw}. If the first difference is at $j_0$, the equation for row $i$ uses a fresh bit $h_{i-j_0}$ of greatest contributing index. Condition on the history before coding. An accepted wrong word must reach the score threshold and have the same syndrome as $U$. By \eqref{count} and a union bound,
\begin{equation}\label{correct}
 \core\le\Pr(\Omega,\widehat U\ne U)
       \le e^{b_N\ln2-\smin}.
\end{equation}
Acceptance may bias $\HEC$. It ignores $\FPA$. Given $Z,\HEC,\CEC$ and acceptance, $\FPA$ remains uniform and independent of $U$ and Eve's system before she acts on the transcript. Privacy amplification~\cite{tomamichel} and Lemma~\ref{lem:accept} give
\begin{equation}\label{secret}
 \begin{aligned}
 \sece&\le\tfrac12\,2^{\ell/2}\acc\,
          2^{-\HH(U\mid Z\HEC\CEC E)_{\rho_{|\Omega}}/2}\\
 &\le\tfrac12\exp\left[\frac{(\ell-b_N)\ln2+\tmax+2N\gamma}{2}\right].
 \end{aligned}
\end{equation}
Together, \eqref{correct} and \eqref{secret} give the two sides of \eqref{interval}. Both estimates apply to the entire word. Neither requires summing the single-round bound \eqref{dwbal}.

\newpage
\section{Achievable key rates and stability}\label{positive}

\subsection{Achievable rate under sequential attacks}
Fix the parameters in \eqref{parameters} and \eqref{costs}. Suppose independent honest repetitions give $g\ge g_*$ and $F\le F_*$, with $F_*\ge0$. If $\kappa\beta(g_*-F_*)>2\gamma$, Protocol~\ref{protocol} with reliable delivery achieves the asymptotic net rate (in bits per initial round)
\begin{equation}\label{generalrate}
 R_{\rm ach}=\frac{\kappa\beta(g_*-F_*)-2\gamma}{\ln 2}.
\end{equation}
By \eqref{gf}, the first term in the numerator is a lower bound on the mean score minus the mean cost. The penalty $2\gamma$ accounts for memory. Security holds against all sequential strategies of Sec.~\ref{keygen}.

To attain \eqref{generalrate}, let $\delta_S,\delta_T$ tend to zero with $N\delta_S^2,N\delta_T^2\to\infty$. Bounded independent increments give $S(U)\ge\smin$ and $T\le\tmax$ with probability tending to one, uniformly for common targets and bounded ranges.

For positive $a_N,c_N$ diverging sublinearly, choose for all sufficiently large $N$
\begin{equation}\label{adjustable}
 \begin{aligned}
 b_N&=\left\lfloor(\smin-a_N)/\ln2\right\rfloor,\\
 \ell&=\left\lfloor b_N-(\tmax+2N\gamma+c_N)/\ln2\right\rfloor .
 \end{aligned}
\end{equation}
Equations~\eqref{correct} and \eqref{secret} bound the two errors by $e^{-a_N}$ and $e^{-c_N/2}/2$ before authentication. Since $S(U)\le k\ln(3/2)$, reaching the threshold implies $k\ge b_N$. The union bound in \eqref{correct} also bounds the probability of \emph{any} other high-scoring word with the same syndrome. This proves honest completion. The two floors in \eqref{adjustable} lose $\theta_N\in[0,2)$ bits in total. Hence
\[
 \frac{\ell}{N}=R_{\rm ach}-\frac{\delta_S+\delta_T}{\ln 2}
 -\frac{a_N+c_N}{N\ln 2}-\frac{\theta_N}{N}.
\]
Authentication consumes $k_{\rm auth}=O(\log N)$ secret bits even on abort, with error $O(N^{-2})$ (Appendix~\ref{deliver}). If $p_{\rm same}$ is the probability that both parties receive the same key, the net yield $(p_{\rm same}\ell-k_{\rm auth})/N$ tends to $R_{\rm ach}$ under reliable delivery.

\subsection{Positive key rate for two-qutrit PPT states}

Theorem~\ref{thm:key} uses fixed margins and a single code over the white-noise interval \eqref{noise}. Let $L_N=N\kappa\beta \pzero$ be the \emph{expected} number of retained marks in the ideal experiment. For all $0\le\nu\le \pzero$ Appendix~\ref{margins} establishes
\begin{equation}\label{honest}
 \inf_\nu g_\nu/\pzero>0.110,\qquad
 \sup_\nu F_\nu/\pzero<0.096 .
\end{equation}
Choose
\begin{equation}\label{fixedsetting}
 \begin{aligned}
 g_*&=0.110\pzero,\quad F_*=0.096\pzero,\\
 \delta_S&=\delta_T=0.001\kappa\beta \pzero .
 \end{aligned}
\end{equation}
Use the resulting thresholds and the following two \emph{independently rounded} lengths in Protocol~\ref{protocol},
\begin{equation}\label{lengths}
 \begin{aligned}
 \smin&=0.109L_N,& \tmax&=0.097L_N,\\
 b_N&=\left\lfloor\frac{0.108L_N}{\ln2}\right\rfloor,&
 \ell&=\left\lfloor\frac{L_N}{256}\right\rfloor .
 \end{aligned}
\end{equation}
The memory correction per expected mark satisfies
\[
 \frac{2N\gamma}{L_N}\le\frac{5\kappa}{\pzero}=\frac5{15360}.
\]
Multiplying the gaps in \eqref{interval} by $\ln2$ converts them to nats. The right gap is then at least $0.001 L_N$. For the left gap put $\eta=0.108-0.097-5/15360-(\ln2)/256>0.00796$. Rounding costs at most $\ln2$ in that gap. Equations~\eqref{correct} and \eqref{secret} give
\begin{equation}\label{finalerrors}
 \core\le e^{-0.001 L_N},\qquad
 \sece\le\tfrac12 e^{(\ln2-\eta L_N)/2}.
\end{equation}
For each fixed $t>0$ in \eqref{trine}, $L_N$ grows linearly with $N$. The concentration and collision arguments above give honest completion uniformly in $\nu$. Subtracting authentication proves \eqref{rate}.

By \eqref{parameters} and \eqref{rate}, $R_t=(\pzero)^2/11\,796\,480$. At $t=2^{-10}$ this gives $1.3051\times10^{-55}$ bits per initial round and decoding may require exhaustive search. The small rate reflects both the scarcity of marks and the thinning needed to protect the retained word. Even the conservative targets in \eqref{fixedsetting} allow a larger asymptotic coefficient on the white-noise interval if we use \eqref{generalrate} with shrinking tolerances. The resulting limit of $\ell/L_N$ is at least $(0.014-5/15360)/\ln2\simeq0.01973$. This comparison changes the code lengths and thresholds, leaving the memory bound unchanged.

\subsection{Stability under perturbations of Bell correlations}

\corollaryhead{cor:stability}{Stability of the separation}
For each fixed $t$ in \eqref{trine}, the table of $\rho_{t,\pzero}$ has a neighborhood in the $15$-dimensional nonsignalling affine space in which every table admits a two-qutrit PPT realization and has zero net key rate in the fixed-setting task of Theorem~\ref{thm:fixed}. With reliable delivery and independent honest repetitions of each table, Protocol~\ref{protocol} with \eqref{fixedsetting} and \eqref{lengths} achieves \eqref{rate} with unchanged sequential security.

The ideal table has exact zeros. We center the neighborhood at the noisy endpoint, where both the state and its partial transpose are positive definite. Perturbations preserve the two strict acceptance margins. To pass from states to correlations we also need independent control of every probability coordinate. Appendix~\ref{open} constructs a right inverse at fixed measurements.

\section{Conclusions}\label{discussion}

We have disproved the revised Peres conjecture by showing that bound entanglement can yield a device-independent secret key. Even with complete knowledge of the source and full control of their local quantum systems, Alice and Bob cannot distill singlets from arbitrarily many copies of the states considered here. Yet with access only to the classical inputs and outputs of uncharacterized devices, they can establish a shared secret at a strictly positive rate.

The same Bell correlations yield zero net key rate whenever Alice uses a single prescribed setting for key generation and the remaining settings serve only as independent, fully public tests. For each such choice there is a realization in which the eavesdropper knows Alice's answer with certainty. The realization can depend on the choice. When Alice chooses privately among three settings, Bob can still recognize rounds in which his predictions are reliable without learning her setting. The correlations across the three settings then constrain the eavesdropper sufficiently for Alice and Bob to extract a shared secret.

The relation between Bell nonlocality and device-independent secrecy remains a fundamental open problem. Bell nonlocality excludes a classical explanation based on predetermined local outcomes. Secret-key distribution additionally requires two observers to establish agreement while preserving their advantage over an eavesdropper. Whether every Bell-nonlocal quantum correlation permits such an advantage when the observers are free to use their measurement choices privately remains unknown. Our results show that device-independent secrecy can persist even when entanglement cannot be distilled and no fixed pair of key-generating measurements suffices under the public-test restriction.

\acknowledgments
This work was funded by the National Natural Science Foundation of China (Grant No.~62371459, No.~12475028, No.~62671305, and No.~62201252), the Fundamental Research Funds for the Central Universities (Grants No.~WK9990250186 and No.~NS2025030).

We used ChatGPT-6.3 Astra, Kimi 3.1 Pro, and DeepSeek to assist in our search for a counterexample to the revised Peres conjecture and in drafting the manuscript.

\linespread{0.968}\selectfont

\clearpage
\linespread{0.986}\selectfont
\appendix
\setlength{\abovedisplayskip}{5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{0pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\setlength{\jot}{2.5pt}

\section*{Overview of the appendices}
Appendix~\ref{supp:A} proves the zero-rate result for a fixed key-generating setting (Theorem~\ref{thm:fixed}). Appendix~\ref{source} constructs the two-qutrit PPT state of Theorem~\ref{thm:key}.

Appendices~\ref{detail}--\ref{deliver} complete the security proof of Sec.~\ref{security}. Appendix~\ref{detail} uses the recursion~\eqref{advance} to bound the collision entropy of the entire raw key upon acceptance. Appendix~\ref{step} constructs the required effects under the measurement constraint~\eqref{constraint}, which Appendix~\ref{measure} derives from quantum state discrimination. Appendix~\ref{deliver} treats privacy amplification and authentication.

Appendix~\ref{margins} establishes stability of the positive key rate under state perturbations. Appendix~\ref{open} extends this result to an open set of Bell correlations (Corollary~\ref{cor:stability}).

\section{Zero key rate for a fixed key-generating setting}\label{supp:A}
We prove Theorem~\ref{thm:fixed}. Fix Alice's target setting $i_0$ before choosing a realization. The construction has to preserve Bob's conditional states for all inputs, even those that will only be tested.

\shorthead{Pairwise refinement.} Let $\sigma_{a|i}$ be Bob's subnormalized conditional states in the PPT realization. For each $i\ne i_0$ we construct positive operators satisfying
\begin{equation}\label{refine}
 \sum_b \sigma^{(i)}_{ab}=\sigma_{a|i_0},\qquad
 \sum_a \sigma^{(i)}_{ab}=\sigma_{b|i}.
\end{equation}
First dilate every binary effect $C$ on Alice's side to a projection with the same embedding $v\mapsto(v,0)$,
\[
 \begin{pmatrix}C&\sqrt{C(I-C)}\\\sqrt{C(I-C)}&I-C\end{pmatrix}.
\]
This local embedding preserves PPT. Jordan's lemma reduces each pair of projections to common invariant blocks of dimension at most two. Dephasing between blocks preserves both families of conditional states. Each projected state $\omega$ is PPT. On a two-dimensional block diagonalize the first projection and choose the remaining phase to make the second real. The positive operator $(\omega+\omega^{T_A})/2$ has the same conditional states, since for each real projector or complement $R$,
\[
 \begin{aligned}
 \Tr_A[(R\otimes I)\omega^{T_A}]
 &=\Tr_A[(R^{\TT}\otimes I)\omega]\\
 &=\Tr_A[(R\otimes I)\omega].
 \end{aligned}
\]
Invariance under partial transposition on the qubit implies separability by Theorem~2 of Ref.~\cite{kraus}. This extra symmetry matters in dimensions $2\times n$ with $n\ge4$. One-dimensional blocks are already separable. In each term of a separable decomposition, assign both answers independently with their Born probabilities. Grouping the weighted Bob states by those answers gives \eqref{refine}.

\shorthead{Compatible realization for all inputs.} Only the first marginal in \eqref{refine} must be common to the different pairs. This is the structure used in guessing a designated input in steering experiments~\cite{minagawa}. Before the input is drawn, sample $a$ with probability $\Tr\sigma_{a|i_0}$, copy it to Eve and Alice's device and prepare a canonical purification of the normalized Bob state. Skip zero probabilities. Alice's device answers $a$ at $i_0$. For each other input $i$ it measures the purifying system with effects
\begin{equation}\label{hj}
 \left(\sigma_{a|i_0}^{-1/2}\,\sigma^{(i)}_{ab}\,\sigma_{a|i_0}^{-1/2}\right)^{\TT}
\end{equation}
on the support, transposed in the purification basis. They sum to the support identity and prepare $\sigma^{(i)}_{ab}$ including the probability of $a$~\cite{hjw}. Bob measures as before. Equation~\eqref{refine} recovers the entire conditional table. The new realization may depend on $i_0$ and need not be PPT.

\shorthead{Public discussion.} Consider the same independently repeated table used for honest completion. The positions of the generation rounds and the fully disclosed tests are chosen independently of the devices' data. Repeat the compatible realization independently. Given Eve's flags, the public tests and an initial shared secret $S_{\rm in}$ of $k_0$ bits, the remaining private views are independent. On the generation rounds Alice's measurement answers are fixed by the flags. Her remaining independent local coins cannot correlate her view with Bob's. The tests reveal both parties' test data. At fixed transcript history, each new message constrains the sender alone once local coins are included. Joint acceptance also imposes one local condition per party. Thus independence persists given $S_{\rm in}$, the flags and public data $Z'$ including the transcript, and acceptance $\Omega$~\cite{mw}. At these fixed values the agreement probability is $\sum_a q_A(a)q_B(a)\le\max_a q_A(a)$ for the two conditional key distributions. Eve can list one mode for each possible $S_{\rm in}$, at most $2^{k_0}$ entries. Comparing membership in this list with a uniform $\ell$-bit key gives
\begin{equation}\label{list}
 \Pr(\Omega,K_A=K_B)\le \Pr(\Omega)2^{k_0-\ell}+\sece .
\end{equation}
The realization preserves the honest distribution and completion probability. With completion tending to one and both errors vanishing, \eqref{list} rules out a positive net rate.

\section{Construction of the two-qutrit PPT state}\label{source}
In the basis of Sec.~\ref{behaviour}, put $\Pi_i=\proj i$ and $R_i=\ket{i+1}\bra{i-1}+\ket{i-1}\bra{i+1}$, with indices modulo three. With $r_G=t^4$ set $a_G=1-r_G+r_G^2$, $\xi_G=(1-2r_G)/a_G$ and $\zeta_G=(2r_G-r_G^2)/a_G$. Define
\begin{equation}\label{rho}
\begin{aligned}
 G&=\sum_{i=0}^2\big[\Pi_i\otimes(I-\Pi_i-\xi_G R_i)
                    +\zeta_G R_i\otimes\Pi_i\big],\\
 \rho_t&=(L\otimes I)G(L\otimes I)/\mathcal N,\\
 \mathcal N&=2(2-\zeta_G)+(2+2\zeta_G)t^2,\qquad L=Q+tP .
\end{aligned}
\end{equation}
Bob measures $\{P,Q\}$ or $\{\Pi_i\}_i$ and Alice measures $\{C_i,I-C_i\}$.

\shorthead{Positivity.} Each $\ket{ii}$ lies in the kernel of $G$. On the two ordered triples $\{\ket{i,i+1}\}_i$ and $\{\ket{i,i-1}\}_i$ it has the form
\[
 \begin{pmatrix}I_3&R\\R^{\TT}&I_3\end{pmatrix},\quad
 R=\begin{pmatrix}-\xi_G&0&\zeta_G\\\zeta_G&-\xi_G&0\\0&\zeta_G&-\xi_G\end{pmatrix}.
\]
The identity $\xi_G^2+\xi_G\zeta_G+\zeta_G^2=1$ gives $I-R^{\TT}R=3\xi_G\zeta_G P\geqop0$. The Schur complement has rank one, so $G$ is positive of rank four. The filter is invertible for $t>0$. Every term is invariant under transposition on Bob. Thus $\rho_t$ has rank four and is PPT. Since $\Tr_B G=(2-\zeta_G)I+3\zeta_G P$, the trace before normalization is $\mathcal N$. At $t=0$ the filter becomes singular and the limiting state is separable,
\[
 \begin{aligned}
 \lim_{t\downarrow0}\rho_t&=\tfrac14\sum_i Q\Pi_i Q\otimes\proj{v_i},\\
 \ket{v_i}&=\ket{i+1}-\ket{i-1}.
 \end{aligned}
\]

\shorthead{Relation to the Yu--Oh state.}
In Eqs.~(2)--(4) of Yu and Oh~\cite{yo}, use $\ket p$ for the distinguished axis, a real orthonormal basis of the $Q$ plane and $\ket{\theta_i}=\sqrt{3/2}\,Q\ket i$. Write $G_{\rm YO}$ for their unnormalized numerator with homogeneous amplitudes $(x,y_{\rm YO},z)=(1/2,r_G,1-r_G)$, before rescaling the three amplitudes to unit norm. Their parameter $z^2-xy_{\rm YO}=(1-r_G)^2-r_G/2$ is positive. Direct expansion gives, for $V_A=2tP-Q$,
\[
 (V_A\otimes I)G_{\rm YO}(V_A\otimes I)
 =(1-r_G+r_G^2)(L\otimes I)G(L\otimes I).
\]

\shorthead{Born probabilities.} The relation
\[
 L\ket{c_i}=\frac{\sqrt3\,t}{\sqrt{1+2t^2}}\ket i
\]
makes the conditional diagnostic distribution given $A=1$ uniform on the other two labels. For a mark, use $\sum_i R_i=3P-I$ and $\bra p R_i\ket p=2/3$. Before and after the filter we find, respectively,
\[
 \begin{aligned}
 {}_B\!\bra pG\ket p_B
 &=\frac{2(1-\xi_G)I+\zeta_G(3P-I)}{3}\\
 &=\frac{2r_GP+r_G^2Q}{a_G},
 \end{aligned}
\]
\[
 {}_B\!\bra p\rho_t\ket p_B=\frac{2r_Gt^2P+r_G^2Q}{a_G\mathcal N}.
\]
Normalizing the second operator gives the conditional state in Section~\ref{behaviour}. Before normalization its trace is $\pone+\pzero$ and its expectation in $\ket{c_i}$ is $\pone$. With $\mathcal Q_t=(1+2t^2)(2+t^2-4r_G+t^2r_G+3r_G^2)$ this yields
\begin{equation}\label{prob}
 \begin{aligned}
 \pA&=3t^2(1-r_G+r_G^2)/\mathcal Q_t,\\
 \pone&=t^2r_G(1+r_G)/\mathcal Q_t,\\
 \pzero&=r_G(2t^4+r_G+t^2r_G)/\mathcal Q_t,\qquad\pid{\rm eq}=0.
 \end{aligned}
\end{equation}
Consequently $d=t^2(3+t^2)/(1+t^4)$ and $\pA/\pone=3(1-r_G+r_G^2)/[r_G(1+r_G)]\le3/t^4$. The noisy table is the convex combination of \eqref{prob} with the white-noise statistics $(p_A,p_{11},p_{01},\pEQ)=$ $(1/3,1/9,2/9,1/9)$ with respective weights $1-\nu,\nu$. Even at $\nu=\pzero$ the Bell functional is positive, since its value is $(1-\nu)(\pone-2\pzero)-2\nu/3$ and $d<10^{-5}$. All noisy states in the theorem are still PPT.

\section{Proof of the collision entropy bound}\label{detail}
\subsection{Classical records and the reference state}
For blocks of total mass $a>0$, \eqref{chi} is $a\,2^{-\HH(U|E)_{\mathsf Q/a}/2}$. It is homogeneous, and monotone under blockwise positive order since $0\pe R\pe S$ implies $\Tr R^2\le\Tr S^2$. For a single nonzero block it equals the trace. Indeed $\Tr \mathsf Q=\Tr[\sigma^{1/2}(\sigma^{-1/4}\mathsf Q\sigma^{-1/4})]\le\|\sigma^{-1/4}\mathsf Q\sigma^{-1/4}\|_2$, with equality for $\sigma=\mathsf Q/\Tr \mathsf Q$ on its support. Singular references are obtained by a full-rank limit.

For an additional classical conditioning label $j$, the corresponding value is $\sum_j\chi(\mathsf Q^j)$~\cite{renyi,beigi}. Indeed dephasing the reference on $j$ cannot increase the objective by data processing. Minimizing over the reference probabilities gives $\inf_{\sum p_j=1}\sum_j\chi(\mathsf Q^j)^2/p_j=(\sum_j\chi(\mathsf Q^j))^2$. Consequently different public records may use different references. All words within a record must share one.

\subsection{Sequential instruments and conditional states}
Recall the blocks in \eqref{potential}. Independent sifting coins can be drawn as the measurements proceed because the devices receive no feedback. If $k<b_N$ we still use the intended sifting record in these blocks.
To make the weighting explicit, let $\tilde\omega_\pi$ be the physical joint block of a fine path $\pi$, including all input, output and coin probabilities. Then
\[
 \omega_{zv}^{(n)}=\sum_{\pi\mapsto(z,v)}e^{-T(\pi)/2}\tilde\omega_\pi .
\]
The partial trace in \eqref{potential} permits a square root of $V$ on each side. All words and records are tested with the same effect. It may act on any part of the stored history.

\shorthead{Instrument representation.} Fix an effect $V$ after round $n+1$ and recall $[V]=\sum_\xi\mathsf K_\xi^\dagger V\mathsf K_\xi$. A row $\xi$ contains the inputs, outputs and all Kraus indices, including the joint update. One instrument, controlled by the stored history, acts on every old block. Summation gives $\varrho_{n+1}=\sum_\xi \mathsf K_\xi\varrho_n\mathsf K_\xi^\dagger$.

Summing the internal indices at fixed inputs and outputs gives
\begin{equation}\label{instrument}
 \sum_{\xi:\,(x,y,a,b)} \mathsf K_\xi^\dagger \mathsf K_\xi
 =p_X(x)p_Y(y)\, A_{a\mid x}\otimes B_{b\mid y}.
\end{equation}
A joint operation before the inputs arrive belongs to the preceding update. The trace-preserving update after the outputs drops out of \eqref{instrument}. With $V$ or $V^s$ inserted between the Kraus operators this cancellation can fail. We use \eqref{instrument} only for unweighted sums.

To see how a later selection acts, let $p_{\rm rep}(\xi)$ be the probability of a given report on the next fine outcome $\xi$. On the old memory this report has effect $V=\sum_\xi p_{\rm rep}(\xi)\mathsf K_\xi^\dagger \mathsf K_\xi$ and probability $\Tr\varrho_n V$. Here $\mathsf K_\xi$ includes the square root of the input probability.

\shorthead{Insufficiency of the selection probability.} Suppose Alice always returns $A=1$ and Bob never marks. Let Eve be trivial and project the stored setting onto $\Ms$. Its probability is $\beta$. Every retained bit is zero, and the projection removes the diagnostic costs. With listing probability $p_{\rm list}=\kappa u^2/2$,
\begin{equation}\label{failure}
 \begin{aligned}
 \frac{\cC_1(V)}{\beta}
 &=1-p_{\rm list}+p_{\rm list}[\sqrt2\,d+(1-d)(1-\zeta_0)]\\
 &=1+p_{\rm list}[(\sqrt2-1)d-2d^2]>e^\gamma .
 \end{aligned}
\end{equation}
Indeed $3t^2\le d<10^{-5}$, $\kappa\le t^8/7680$. The increase above one exceeds $3\kappa t^5/5$, whereas $e^\gamma-1\le5\kappa^2/6$ by concavity. Hence a bound of the form $\cC_n(V)\le e^{n\gamma}\Tr\varrho_n V$ would already fail in one round.

\subsection{Collision bound for a single retained bit}\label{writebit}
Fix an old word. In the notation of \eqref{par}, $P'=\mathsf Q_{\rm f}+\mathsf Q_{\rm z}$ is the total block for retaining a bit, with $\mathsf Q_{\rm z}$ its fixed-zero part. We need the same estimate for all the old words in a record.
The two auxiliary coordinates encode total weight and bias. Only $A=1$ contributes to the bias. Define
\begin{equation}\label{aux}
 v_A=(1,A/\sqrt2)^{\TT},\qquad L_A=v_Av_A^{\TT}.
\end{equation}

\lemmahead{lem:bit}{Two-coordinate collision bound} For positive $\mathsf Q_{\rm f},\mathsf Q_{\rm z},D'$,
\begin{equation}\label{write}
 \begin{gathered}
 L_0\otimes \mathsf Q_{\rm f}+L_1\otimes \mathsf Q_{\rm z}\pe I_2\otimes D'\\
 \Longrightarrow\quad
 \|P'\|_2^2+\|\mathsf Q_{\rm z}\|_2^2\le\|D'\|_2^2 .
 \end{gathered}
\end{equation}
\emph{Proof.} Write $\mathsf B$ for the left side of the premise. Since $0\pe\mathsf Q_{\rm z}\pe P'\pe D'$, we can restrict to the support of $D'$. Normalizing $\mathsf B$ by $I_2\otimes(D')^{-1/2}$ gives a positive contraction. Squaring it and undoing the normalization yields
\[
 \mathsf B(I_2\otimes(D')^{-1})\mathsf B\pe\mathsf B .
\]
Its upper left block gives
\[
 P'(D')^{-1}P'+\tfrac12\mathsf Q_{\rm z}(D')^{-1}\mathsf Q_{\rm z}\pe P'.
\]
For Hermitian $X$, $\Tr[D'X(D')^{-1}X]\ge\Tr X^2$. In the eigenbasis of $D'$, pair the terms $ij$ and $ji$ and use $d_i/d_j+d_j/d_i\ge2$ for the eigenvalues $d_i,d_j$. Tracing the last block inequality against $2D'$ gives
\[
 \begin{aligned}
  2\|P'\|_2^2+\|\mathsf Q_{\rm z}\|_2^2
       &\le2\Tr(D'P')\\
       &\le\|D'\|_2^2+\|P'\|_2^2 .
 \end{aligned}
\]
Canceling $\|P'\|_2^2$ proves \eqref{write}. \hfill\rule{1ex}{1ex}

\shorthead{Transfer to Eve's system.}
Fix an old word and absorb the congruence by $\sigma^{-1/4}$ on Eve into its joint block $\widetilde\omega$ on $\cD_n E$. Set
\[
 \Phi(X)=\Tr_{\cD_n}[(X\otimes I_E)\widetilde\omega],
 \qquad \Psi(X)=\Phi(X^{\TT}).
\]
The Choi matrix of $\Psi$ is $\widetilde\omega\geqop0$, so $\Psi$ is completely positive. Given the premise of \eqref{write} on the devices, transpose the \emph{entire} inequality and apply $\mathrm{id}_2\otimes\Psi$. Since each $L_A$ is real symmetric, this replaces the three device operators by their images under $\Phi$. Lemma~\ref{lem:bit} now applies on Eve's system. This argument works separately for each old word with the same reference $\sigma$.

\shorthead{Conditional sifting probabilities.} Set $e_0=u^2$, $e_1=1$. For listing probability $p_{\rm list}=\kappa e_b/2$ on $\Ms$ and $p_{\rm list}=0$ on $\Ds$, the six conditional probabilities $\pi_c(\xi)$ on row $\xi$ are
\begin{equation}\label{symbols}
\begin{aligned}
\pi_{\rar}&=p_{\rm list}(1-A+Ad),\quad \pi_-=p_{\rm list}A(1-d),\\
\pi_j&=(1-p_{\rm list})A(\kappa/2)\,\mathbf{1}_{\{X=j\}},\\
\pi_\bot&=(1-p_{\rm list})(1-A\kappa/2).
\end{aligned}
\end{equation}
Here $j=0,1,2$ labels Alice's reported input. Reports can arise on either $\Ms$ or $\Ds$.

\subsection{Single-round recursion}\label{forward}
Fix $V$ after the new round. Let $\tau_c(\xi)$ be the cost of symbol $c$ on row $\xi$. It is $w_b$ for a discard with $B=b$, $w_D$ for a matching diagnostic report and zero otherwise. Define
\begin{equation}\label{pullback}
 \begin{aligned}
 \mathsf T_c(\xi)&=\begin{cases}
 \pi_{\rar}(\xi)L_A& c=\rar,\\
 \pi_c(\xi)e^{-\tau_c(\xi)/2}I_2& c\ne\rar ,
 \end{cases}\\
 \mathsf Y_c&=\sum_\xi \mathsf T_c(\xi)\otimes \mathsf K_\xi^\dagger V\mathsf K_\xi .
 \end{aligned}
\end{equation}
For a nonwriting symbol, $\mathsf Y_c=I_2\otimes \Gamma_c$ with $\Gamma_c=\sum_\xi \pi_c(\xi)e^{-\tau_c(\xi)/2}\mathsf K_\xi^\dagger V\mathsf K_\xi$. Pulling the effect back through the instrument gives exactly $\mathcal E_{zc,v}^{(n+1)}(V)=\mathcal E_{zv}^{(n)}(\Gamma_c)$. For $\rar$, define the two device operators
\[
 \begin{aligned}
 D_{\rm f}&=\sum_{\xi:A=0}\pi_{\rar}(\xi)\mathsf K_\xi^\dagger V\mathsf K_\xi,\\
 D_{\rm z}&=\sum_{\xi:A=1}\pi_{\rar}(\xi)\mathsf K_\xi^\dagger V\mathsf K_\xi .
 \end{aligned}
\]
The blocks for bits zero and one are $\mathcal E^{(n)}_{zv}(D_{\rm f}/2+D_{\rm z})$ and $\mathcal E^{(n)}_{zv}(D_{\rm f}/2)$. In particular, $\mathsf Y_{\rar}=L_0\otimes D_{\rm f}+L_1\otimes D_{\rm z}$ is exactly the operator in the premise of \eqref{write} on the devices.

\lemmahead{lem:step}{Single-round operator bound} Put $\lambda_\bot=1$ and $\lambda_c=\kappa/6$ for the five other symbols. Keeping the five nonwriting $\Gamma_c$ fixed, there is an effect $\Gamma_{\rar}$ such that
\begin{equation}\label{one}
 \begin{gathered}
 \mathsf Y_{\rar}\pe I_2\otimes \Gamma_{\rar},\qquad 0\pe \Gamma_c\pe I ,\\
 \sum_c\lambda_c^{1-s}\Gamma_c^s=[V^s].
 \end{gathered}
\end{equation}
Appendix~\ref{step} proves this using the measurement constraints. The $\Gamma_c$ need not form a measurement.

\shorthead{Collision bound after sifting.} Apply the transfer above with $D'=\Gamma_{\rar}$, then \eqref{write} and \eqref{par} for each old word. Sum the squared norms over $v$ at fixed $\sigma$ and take square roots. The inequality holds for every $\sigma$, so taking infima gives
\[
 \sqrt2\,\chi((\mathcal E_{z\rar,va}^{(n+1)}(V))_{v,a})
 \le\chi((\mathcal E_{zv}^{(n)}(\Gamma_{\rar}))_v).
\]
Multiplication by $2^{k(z)/2}$ gives $\Xi_{z\rar}(V)\le \Xi_z(\Gamma_{\rar})$. For each other symbol the identity after \eqref{pullback} gives $\Xi_{zc}(V)=\Xi_z(\Gamma_c)$. These are the six separate bounds in \eqref{advance}. The effects depend only on the common instrument and $V$, as required in \eqref{propagate}.

\subsection{Syndrome leakage and acceptance}\label{acceptproof}
At $V=I$ write $\mathcal E_{zv}=\mathcal E_{zv}^{(N)}(I)$. Fix $z$ with $k\ge b_N$ and a matrix $\HEC$. Let $P^{\Omega,\HEC}_{zv}$ be the true block for Eve restricted to paths accepted with this $\HEC$, including the probability of $z,v$ but excluding the prior on $\HEC$. Every accepted path has $T\le t_{\max}$. Summing the positive path contributions therefore gives
\begin{equation}\label{acceptorder}
 P^{\Omega,\HEC}_{zv}\pe e^{t_{\max}/2} \mathcal E_{zv}.
\end{equation}
The syndrome splits the words into at most $2^{k-b_N}$ groups. At a fixed reference $\sigma$ write $x_v=\|\sigma^{-1/4}\mathcal E_{zv}\sigma^{-1/4}\|_2$. By \eqref{acceptorder} and scalar Cauchy--Schwarz,
\begin{equation}\label{leak}
 \begin{aligned}
 &\sum_a\chi((P^{\Omega,\HEC}_{zv})_{\HEC v=a})\\
 &\quad\le e^{\tmax/2}\sum_a\left(\sum_{\HEC v=a}x_v^2\right)^{1/2}\\
 &\quad\le e^{\tmax/2}2^{(k-b_N)/2}\left(\sum_v x_v^2\right)^{1/2}.
 \end{aligned}
\end{equation}
Take the infimum on the right, multiply by the prior $\Pr(\HEC\mid z)$ and sum over $\HEC,z$. Classical conditioning identifies the resulting sum with the left side of \eqref{accepted}. The right side is at most $2^{-b_N/2}e^{t_{\max}/2}\cC_N(I)$. This proves Lemma~\ref{lem:accept}. For lengths that force an abort the contribution is zero. The matrix $\HEC$ can be biased by acceptance. Only its distribution before acceptance entered the calculation.

\section{Proof of the single-round operator bound}\label{step}
For each nonwriting symbol, $\mathsf Y_c=I_2\otimes\Gamma_c$ already fixes the effect. To construct the remaining one we keep the two auxiliary coordinates until after summing the six contributions.

\subsection{Construction of the retention effect}
With the definitions of \eqref{pullback}, it suffices to establish
\begin{equation}\label{sumY}
 \sum_c\lambda_c^{1-s}\mathsf Y_c^s\pe I_2\otimes[V^s] .
\end{equation}
Indeed for each $c\ne\rar$ the two coordinates are identical. Subtract these five contributions to obtain
\[
 \begin{aligned}
 0&\pe\lambda_{\rar}^{1-s}\mathsf Y_{\rar}^s\pe I_2\otimes R_*,\\
 R_*&=[V^s]-\sum_{c\ne\rar}\lambda_c^{1-s}\Gamma_c^s .
 \end{aligned}
\]
Here $0\pe R_*\pe I$ since $[I]=I$. The L\"owner--Heinz inequality for the exponent $1/s$ gives $\mathsf Y_{\rar}\pe I_2\otimes \Gamma_{\rar}$ for $\Gamma_{\rar}=\lambda_{\rar}^{1-1/s} R_*^{1/s}$. This effect saturates the sum rule in \eqref{one}. The five other operators are effects directly from \eqref{pullback}. This subtraction works because only one symbol appends a bit.

\subsection{Operator Jensen inequality}
For maps $G_\xi$ with $\sum_\xi G_\xi^\dagger G_\xi\pe\lambda I$, $\lambda>0$ and $M_\xi\geqop0$, operator Jensen~\cite{jensen} gives, for $1<s\le2$,
\begin{equation}\label{jensen}
 \lambda^{1-s}\left(\sum_\xi G_\xi^\dagger M_\xi G_\xi\right)^s
 \pe\sum_\xi G_\xi^\dagger M_\xi^s G_\xi .
\end{equation}
Indeed, stack the maps $G_\xi/\sqrt\lambda$ into a contraction and compress the direct sum of the $M_\xi$. The function $t^s$ is operator convex in this range and vanishes at zero, so the compression inequality gives \eqref{jensen} after rescaling.

\shorthead{Nonsilent outcomes.} Each $\mathsf T_c(\xi)$ with $c\ne\bot$ is bounded by $(\kappa/2)I_2$. For a retained $A=1$ this uses $\|L_1\|_\infty=3/2$ and $3d/2<1$. Each list symbol requires Bob's setting $\Ms$. A specific setting report requires Alice to have chosen that setting. In either case the instrument summed over all outcomes with the required setting has $\sum_\xi\mathsf K_\xi^\dagger \mathsf K_\xi=I/3$ by fresh inputs and trace preservation. Thus for $G_\xi=\mathsf T_c(\xi)^{1/2}\otimes \mathsf K_\xi$ the normalization bound is $\kappa I/6$. Taking $M_\xi=I_2\otimes V$ gives
\begin{equation}\label{nonsilent}
 \lambda_c^{1-s}\mathsf Y_c^s\pe\sum_\xi \mathsf T_c(\xi)\otimes \mathsf K_\xi^\dagger V^s\mathsf K_\xi .
\end{equation}
This reasoning concerns the physical instrument before insertion of $V$. No setting probability is assumed conditional on a future event.

\subsection{Reweighting of the silent outcome}\label{silentsec}
For silence put $p_\xi=\pi_\bot(\xi)$. Its effect $\Gamma_\bot=\sum_\xi p_\xi\mathsf K_\xi^\dagger V\mathsf K_\xi$ has many factorizations. For any $h_\xi>0$ with $\sum_\xi h_\xi\mathsf K_\xi^\dagger\mathsf K_\xi\pe I$, use $G_\xi=\sqrt{h_\xi}\mathsf K_\xi$ and $M_\xi=(p_\xi/h_\xi)V$ in \eqref{jensen}. Then
\begin{equation}\label{silent}
 \Gamma_\bot^s\pe\sum_\xi p_\xi(p_\xi/h_\xi)^{s-1}\mathsf K_\xi^\dagger V^s \mathsf K_\xi.
\end{equation}
This substitution changes the upper bound while leaving $\Gamma_\bot$ fixed. The same effect occurs in both coordinates, so we may choose their weights independently. At $h_\xi=1$ the coefficient is at most $p_\xi$. Adding \eqref{nonsilent} then gives a coefficient bounded by $I_2+\kappa\Delta_\xi$, where
\[
 \Delta_\xi=\frac{\sum_c \mathsf T_c(\xi)-I_2}{\kappa},\qquad \Pi=\operatorname{diag}(0,1).
\]
The first coordinate records total probability and has no positive excess. In the bias coordinate set $h_\xi=1+\delta_\xi$. For $p=p_\xi$ and $-1<\delta\le p$, concavity of $t^\kappa$ gives
\[
 \begin{aligned}
 p\left(\frac p{1+\delta}\right)^\kappa
 &\le p-\kappa p\left(1-\frac p{1+\delta}\right)\\
 &\le p-\kappa\frac{\delta}{1+\delta}.
 \end{aligned}
\]
The second step uses $(1-p)(p-\delta)\ge0$. It now suffices to show
\begin{equation}\label{delta}
 \Delta_\xi\pe\frac{\delta_\xi}{1+\delta_\xi}\Pi,\qquad
 \sum_\xi\delta_\xi \mathsf K_\xi^\dagger \mathsf K_\xi\pe0 .
\end{equation}
The first inequality bounds the combined coefficient of each $\mathsf K_\xi^\dagger V^s\mathsf K_\xi$ by $I_2+\kappa(\Delta_\xi-\delta_\xi\Pi/(1+\delta_\xi))\pe I_2$. Summing gives \eqref{sumY}. The second inequality is exactly the normalization of the Jensen weights, independent of $V$.

\shorthead{Choice of the corrections.}
On $\Ms$ with $A=1,B=b$ the retention probability and the loss of weight from a discounted discard, divided by $\kappa$, are respectively
\[
 a_b=e_bd/2,\qquad \eta_b=e_b(1-d)\zeta_b/2 .
\]
The ratio $a_b^2/\eta_b$ is precisely $m_b$ in \eqref{charge}. Substitution in \eqref{pullback} gives the middle column below.
\begin{center}
\small\setlength{\tabcolsep}{3pt}\renewcommand\arraystretch{1.24}
\begin{tabular}{@{}lcc@{}}
\toprule
Physical row & $\Delta_\xi$ & $\delta_\xi$\\\midrule
$\Ms,\ A=0,\ B=b$&$-e_b\Pi/2$&$-e_b/3$\\
$\Ms,\ A=1,\ B=b$&$a_b(L_1-I_2)-\eta_b I_2$&$m_b/2$\\
$\Ds,\ A=1,\ B=X$&$-3u I_2/2$&$-u$\\
Other rows&$0$&$0$\\\bottomrule
\end{tabular}
\end{center}
In every row $p_\xi\ge1-\kappa$. For $\Delta_\xi\pe-q_0\Pi$ with $0\le q_0\le1/2$, the first inequality of \eqref{delta} holds for $\delta=-2q_0/3$ since $2/3\le1/(1+q_0)$. Taking $q_0=e_b/2$ or $3u/2$ gives the two negative entries. For the positive entry suppress $b$ and evaluate on $v=(z,1)^{\TT}$,
\[
 \begin{aligned}
 v^\dagger\Delta_\xi v&=-\eta\left|z-\frac{a}{\sqrt2\eta}\right|^2+\frac{m-a}{2}-\eta\\
 &\le\frac{m-a}{2}\le\frac{m}{2+m}=\frac{\delta}{1+\delta}.
 \end{aligned}
\]
The last bound uses $m^2\le e_bu^2\le e_bd=2a$ by \eqref{parameters}. Homogeneity covers every nonzero second entry. For a zero second entry use the upper left element $-\eta$. The largest positive correction is at most $3u/10$, well below the minimum silent probability. Thus $-1<\delta_\xi\le p_\xi$. This proves the first part of \eqref{delta}. Appendix~\ref{measure} verifies the normalization.

\section{Measurement constraints from quantum state discrimination}\label{measure}

To finish Lemma~\ref{lem:step} we prove the second inequality of \eqref{delta}. Use the arbitrary effects of \eqref{obs} and put
\begin{equation}\label{effects}
 M_{u^2}=u^2P_0+P_1,\qquad
 M_{\rm bias}=\tfrac{u^2}{4}P_0+\tfrac{3u}{5}P_1 .
\end{equation}
On $\Ms$ the conditional mean correction is $-\Aavg0M_{u^2}/3+\Aavg1 M_{\rm bias}/2$. On $\Ds$ it is $-uK_{\rm eq}/3$. The probabilities of the settings are $1/3$ and $2/3$. By \eqref{instrument},
\begin{equation}\label{averagecorrection}
 \sum_\xi\delta_\xi \mathsf K_\xi^\dagger \mathsf K_\xi
 =-\tfrac19\left(\Aavg0M_{u^2}+2uK_{\rm eq}-\tfrac32 \Aavg1 M_{\rm bias}\right).
\end{equation}
Here the joint update cancels because there is no future effect in this sum. The expression in parentheses is exactly the difference in \eqref{constraint}.

\shorthead{Binary state discrimination.}
Write $R_m=M_{u^2}+3M_{\rm bias}/2$. Since $\Aavg1=I-\Aavg0$, it suffices to prove
\[
 3\Aavg0R_m+6uK_{\rm eq}\geqop\tfrac92 M_{\rm bias} .
\]
Recall $0\pe I-K_{\rm eq}\pe3\Aavg0$. Choose the operator
\[
 H_0=\tfrac76uP_0+P_1,\qquad
 R_m=\tfrac{11u^2}{8}P_0+(1+\tfrac9{10}u)P_1 .
\]
The inequality $H_0^2\pe R_m$ follows from $49/36<11/8$ and $P_0P_1\geqop0$. Indeed, for any scalar $\theta$, the square of $\theta P_0+P_1$ equals $\theta^2P_0+P_1-(1-\theta)^2P_0P_1$. Since $\Aavg0$ commutes with Bob's effects, congruence gives
\begin{equation}\label{test}
 H_0(I-K_{\rm eq})H_0+6uK_{\rm eq}\pe3\Aavg0R_m+6uK_{\rm eq} .
\end{equation}
In a unit vector $\ket\psi$, the expectation on the left is the sum of the two unnormalized errors when the test $\{K_{\rm eq},I-K_{\rm eq}\}$ assigns $K_{\rm eq}$ to $H_0\ket\psi$ and $I-K_{\rm eq}$ to $\sqrt{6u}\ket\psi$. These two vectors overlap. To bound the error directly, take any real $\vartheta$ and add the positive operators
\[
 \begin{aligned}
 &(H_0-\vartheta I)(I-K_{\rm eq})(H_0-\vartheta I),\\
 &\left(\sqrt{6u}I-\frac{\vartheta H_0}{\sqrt{6u}}\right)
 K_{\rm eq}\left(\sqrt{6u}I-\frac{\vartheta H_0}{\sqrt{6u}}\right).
 \end{aligned}
\]
The mixed terms sum to $-2\vartheta H_0$. Using $I-K_{\rm eq}\pe I$ and $H_0K_{\rm eq}H_0\pe H_0^2\pe R_m$ in the terms quadratic in $\vartheta$ yields
\begin{equation}\label{overlap}
 H_0(I-K_{\rm eq})H_0+6uK_{\rm eq}
 \geqop 2\vartheta H_0-\vartheta^2\left(I+\frac{R_m}{6u}\right).
\end{equation}
No interchange of $K_{\rm eq}$ and $P_1$ has been made.

\shorthead{Positivity of the coefficients.}
Set $\vartheta=c_*u$ with $c_*=8/5$. Subtracting $9M_{\rm bias}/2$ from the right side of \eqref{overlap} gives $u^2 f_0(u)P_0+u f_1(u)P_1$ with
\begin{equation}\label{polynomial}
 \begin{aligned}
 f_0(u)&=\tfrac73 c_*-c_*^2(1+11u/48)-9/8,\\
 f_1(u)&=2c_*-c_*^2(1/6+23u/20)-27/10 .
 \end{aligned}
\end{equation}
The coefficient $7/6$ fits below $\sqrt{11/8}$, and $8/5$ is a common admissible choice for both lines. Both functions decrease with $u$. At $u=2^{-15}$ they are $1979/40960$ and $56251/768000$, respectively. Both are positive throughout the range. This proves \eqref{constraint} for arbitrary positive operator-valued measurements and, by \eqref{averagecorrection}, completes Lemma~\ref{lem:step}.

\subsection{Correction for imperfect exclusion}\label{imperfect}
Return to the conditional subensemble of Sec.~\ref{scalar}, now allowing matches. Recall $a=\langle \Aavg0M_{u^2}\rangle$, $x_j=\langle \Aavg1 P_j\rangle$, $b=d(u^2x_0+x_1)$ and $\varpi=a+b$. Use $m_0=u^2/4$ and $m_1=3u/5$ as before.
Put $c_D=2u\langle K_{\rm eq}\rangle$. The measurement inequality \eqref{constraint} gives
\begin{equation}\label{weighted}
 a+c_D\ge\tfrac32(m_0x_0+m_1x_1).
\end{equation}
Here a coefficient of one suffices. The factor $3/2$ was needed in the proof with memory. For $a+c_D>0$,
\[
 \begin{aligned}
 \sqrt{\varpi^2+b^2}-\varpi
 &\le c_D+\sqrt{(\varpi+c_D)^2+b^2}-(\varpi+c_D)\\
 &\le c_D+\frac{b^2}{2(a+c_D)} .
 \end{aligned}
\]
The fraction obeys the same bound as in \eqref{charge}. If $a+c_D=0$ then $b=0$ and there is no excess. In the same units the weight removed by matching reports is
\[
 \frac{(1-\beta)\kappa/2}{\beta\kappa/2}\,
 \frac{\langle K_{\rm eq}\rangle}{3}\,\zeta_D=2u\langle K_{\rm eq}\rangle=c_D .
\]
This fixes the diagnostic discount $\zeta_D=3u$.

\subsection{Single-round conditional entropy}\label{entropy}
Consider any one-round realization and interpret $g,F$ using its own statistics. Use the variables of \eqref{dwbal} and let $\tau$ be the single-round cost. In the absence of future selections the one-step argument gives the sharper $\cC_1(I)\le1$. Indeed, $\delta/(1+\delta)\le\delta$ in \eqref{delta} implies $\sum_c \mathsf Y_c\pe I_2\otimes I$ at $V=I$. Subtract the five scalar-coordinate contributions and apply Lemma~\ref{lem:bit} with their positive remainder. The empty word has collision quantity equal to its mass. Summing these bounds gives the asserted inequality.

Put $p_{\rm ret}=\Pr(Z_{\rm s}=\rar)$. If $p_{\rm ret}>0$, let $\rho_{\rm ret}$ be the normalized retained state. Removing the five discounted nonwriting terms gives
\[
 \begin{aligned}
 p_{\rm ret}\,2^{(1-\HH(U_{\rm s}|E)_{\rho_{\rm ret}})/2}
 &\le p_{\rm ret}+\E(1-e^{-\tau/2})\\
 &\le p_{\rm ret}+\tfrac12\E\tau .
 \end{aligned}
\]
Take logarithms and use $\ln(1+x)\le x$ and $H(U_{\rm s}|E)\ge\HH(U_{\rm s}|E)$ on the retained state~\cite{renyi,beigi}. On retained marks Bob predicts with probabilities $(3/4,1/4)$ and on other retained positions with $(1/2,1/2)$. His mean logarithmic loss is $p_{\rm ret}-\kappa\beta g/\ln2$ bits per initial round. This cross-entropy upper bounds his conditional entropy. We obtain, also when $p_{\rm ret}=0$,
\begin{equation}\label{dw}
 \begin{aligned}
 H(U_{\rm s}|EZ_{\rm s})&\ge p_{\rm ret}-\kappa\beta F/\ln2,\\
 H(U_{\rm s}|B_{\rm cl}Z_{\rm s})&\le p_{\rm ret}-\kappa\beta g/\ln2 .
 \end{aligned}
\end{equation}
Subtracting proves \eqref{dwbal}. For a device with memory we use \eqref{accepted} directly.

For an example illustrating the limits of the Bell criterion, mix the ideal table with a local behavior with $A=0$ and no marks. Every positive ideal fraction gives a strict violation of \eqref{bell}, yet the mean score can be made arbitrarily small.

\section{Privacy amplification and authenticated communication}\label{deliver}
\subsection{Privacy amplification with a classical record}
For the collision form of privacy amplification~\cite{tomamichel}, fix $z,\HEC,\CEC$ and write $f$ for the random matrix $\FPA$. Include the probability of this label in the accepted blocks $P_v$. With $\mathsf X_v=\sigma^{-1/4}P_v\sigma^{-1/4}$, expansion of the square gives
\begin{equation}\label{leftover}
 \begin{aligned}
 &\E_f\sum_a\left\|\sum_v(\mathbf{1}_{\{fv=a\}}-2^{-\ell})\mathsf X_v\right\|_2^2\\
 &=\sum_{v,w}\big(\Pr_f(fv=fw)-2^{-\ell}\big)\Tr \mathsf X_v\mathsf X_w\\
 &\le\sum_v\|\mathsf X_v\|_2^2 .
 \end{aligned}
\end{equation}
For distinct words the coefficient is nonpositive and $\Tr \mathsf X_v\mathsf X_w\ge0$. For equal words it is at most one. The ideal term uses Eve's actual marginal, including the label. By Schatten H\"older, $\|\sigma^{1/4}D\sigma^{1/4}\|_1\le\|D\|_2$. Cauchy--Schwarz over output values and the uniform seeds followed by the infimum over $\sigma$ now bounds the label's contribution to trace distance by $2^{\ell/2}\chi((P_v)_v)/2$. Adding over classical labels proves \eqref{secret}. There is no measurement restriction on Eve.

\subsection{Authentication cost}
Fix message formats in advance and allow one verification attempt per slot. With fixed-alphabet arrays for positions and reports, messages have length $O(N)$ bits including the seeds. An $m\times k$ Toeplitz matrix uses $k+m-1$ seed bits for positive dimensions and none for zero rows.

Use universal hashing~\cite{wc} over a binary extension field of order $N^3\le Q_{\rm auth}<2N^3$. Encode the message with direction, slot, session and length injectively as a polynomial of degree at most $cN$ with zero constant term. Each slot uses a fresh uniform secret field element as the evaluation point and another as an independent additive mask. Send the masked evaluation as tag. Reject malformed messages. For an honest tag the mask keeps the point uniform. A substitution has to solve a nonconstant polynomial equation of degree at most $cN$ for a specified tag difference, whereas an injection without a tag from the sender must guess the mask. Independence across slots permits conditioning on earlier transcripts. A union bound gives forgery probability $O(N^{-2})$ and secret consumption $6\log_2 Q_{\rm auth}=O(\log N)$ bits. The legitimate tags add no information about the raw key.

\subsection{Incomplete delivery}
Missing or invalid messages cause local abort. Compare the real execution with one that turns every attempted replacement into a blocked message. Only a forgery can distinguish these executions. Blocking either initial message prevents all key output. Blocking the final acceptance may leave Bob alone with a key. Keep both delivery flags. Replace Bob's output by Alice's on accepted paths at cost at most \eqref{correct}. Replace the resulting shared key by a fresh uniform key at cost \eqref{secret}. A decision to suppress delivery, including a decision based on a quantum operation by Eve on her system and the public messages, can be applied to this comparison by trace-distance contraction. The ideal key is delivered to exactly the parties that receive a key. Branches stopped at an earlier slot have no output and retain their real public history. The two errors and the forgery probability add.

\section{Noise tolerance and stability of the PPT realization}\label{margins}
\subsection{Uniform bounds over the white-noise interval}
For $0\le\nu\le \pzero$ the noisy table in Appendix~\ref{source} gives $p_{11}=(1-\nu)\pone+\nu/9$, $p_{01}=(1-\nu)\pzero+2\nu/9$, $\pEQ=\nu/9$. Using $d\pone=\pzero$, the first line of \eqref{gf} yields
\begin{equation}\label{gain}
 \frac g{\pzero}\ge (1-\pzero)\frac{\ln(27/16)}4-\frac{\ln(4/3)}{18}>0.110 .
\end{equation}
From \eqref{prob}, $d\le 3.001t^2$, $\pA/\pone\le3/t^4$, $\pzero\le2t^8$. Thus $p_{10}\le \pA-\pone+2\nu/9\le \pA$, $p_{11}\le \pone+\nu/9\le1.001\pone$. The two discard parameters satisfy $\zeta_0,\zeta_1<10^{-4}$, and $\zeta_D<1/2$. Applying $-\ln(1-z)\le z/(1-z)$ in \eqref{costs} gives
\begin{equation}\label{fee}
\begin{aligned}
 F/\pzero&\le 1.001^2 d\left(2u^2 \pA/\pone+5/(6u)\right)+12u/9\\
 &\le 1.001^2\cdot 3.001(6t+5\sqrt t/6)+12u/9\\
 &<0.096 .
\end{aligned}
\end{equation}
The right side increases to less than $0.095968$ at $t=2^{-10}$. To bound the logarithms in \eqref{gain} and the secrecy exponent use $\ln x=2\sum_{j\ge0}z^{2j+1}/(2j+1)$ with $z=(x-1)/(x+1)$. For $x\ge1$ the remainder after $m$ terms is at most $2z^{2m+1}/[(2m+1)(1-z^2)]$. For the ideal case the same substitutions with $\pEQ=0$ give the cost scaling below \eqref{scale}.

\subsection{A neighborhood of PPT states}
At the noisy endpoint $\rho_*=\rho_{t,\pzero}$, both $\rho_*$ and $\rho_*^{T_B}$ have minimum eigenvalue at least $\pzero/9$. Let $\Delta$ be Hermitian and traceless with $\|\Delta\|_1/2<\pzero/100$. Since
\[
 \begin{aligned}
 \|\Delta^{T_B}\|_\infty
 &\le\|\Delta^{T_B}\|_2=\|\Delta\|_2\\
 &\le\|\Delta\|_1<\pzero/50 ,
 \end{aligned}
\]
both $\rho_*+\Delta$ and its partial transpose remain positive definite.

Each of $p_{11},p_{01},p_{10},\pEQ$ is an event probability averaged over inputs, so each changes by less than $\pzero/100$. Denote the endpoint means by $g_{\rm end},F_{\rm end}$. From \eqref{gf},
\begin{equation}\label{stable}
\begin{aligned}
 \frac{100|g-g_{\rm end}|}{\pzero}
 &\le\tfrac d2\ln(3/2)+\tfrac14\ln(4/3)\\
 &<0.073,\\
 \frac{100|F-F_{\rm end}|}{\pzero}
 &\le\tfrac{1-d}{2}(u^2w_0+w_1)+w_D\\
 &<0.001.
\end{aligned}
\end{equation}
The last bounds use $d\le3.001t^2$, $u=t^{3/2}\le2^{-15}$ and $w_j\le2\zeta_j/(1-\zeta_j)$. Thus \eqref{honest} implies $g>0.109\pzero$ and $F<0.097\pzero$ with uniform slack. The concentration argument in Sec.~\ref{positive} still applies with the fixed thresholds in \eqref{lengths}. The stricter targets in \eqref{honest} are not required on this neighborhood. In particular $g-F>0$, so these states are entangled by the Bell comparison in Sec.~\ref{intuition}. Theorem~\ref{thm:fixed} applies to each of their tables.

\section{Stability in the space of Bell correlations}\label{open}
We complete the proof of Corollary~\ref{cor:stability}. Appendix~\ref{margins} gives a neighborhood of states around $\rho_{t,\pzero}$. Continuity alone does not establish the claim about observed correlations. Even a large set of states might map into a lower-dimensional set of tables. We exhibit a right inverse for the measurement map with all five measurements fixed.

\shorthead{Independent coordinates.} Take the three probabilities of $A=1$ at the three inputs, Bob's probabilities of $B=0,1$ on $\Ds$ and of $B=1$ on $\Ms$, and the nine joint probabilities pairing these events. Normalization and nonsignalling recover every other entry. These $3+3+9=15$ coordinates are expectations of tensor products from
\begin{equation}\label{span}
 \begin{aligned}
 \mathcal A&=\{I,C_0,C_1,C_2\},\\
 \mathcal B&=\{I,\Pi_0,\Pi_1,P\},
 \end{aligned}
\end{equation}
omitting $I\otimes I$. Here $C_i=\proj{c_i}$ are the specified qutrit projectors. On Bob's side the first three operators span the diagonals and $P$ has off-diagonal entries. On Alice's side apply the invertible congruence $X\mapsto LXL$. By \eqref{filter} the projectors $C_i$ become nonzero multiples of the three coordinate projectors. The identity becomes $Q+t^2P$, which has off-diagonal entries. Both sets are therefore linearly independent.

\shorthead{Perturbations of the state.} Order each set as in \eqref{span}, starting at index 0. Write $\widehat A_i$ and $\widehat B_j$ for the Hermitian dual bases in their respective real spans under the trace pairing. For any prescribed changes $v_{ij}$ of the fifteen coordinates, set
\[
 \Delta(v)=\sum_{(i,j)\ne(0,0)}v_{ij}\,\widehat A_i\otimes\widehat B_j .
\]
Pairing with $I\otimes I$ gives zero, so $\Delta(v)$ is traceless. Pairing with each other product gives exactly its requested change. A sufficient condition on $v$ is that the upper bound below be strictly smaller than $\pzero/100$,
\[
 \begin{aligned}
 \tfrac12\|\Delta(v)\|_1
 &\le \tfrac12\sum_{(i,j)\ne(0,0)}
 |v_{ij}|\,\|\widehat A_i\|_1\|\widehat B_j\|_1\\
 &<\pzero/100.
 \end{aligned}
\]
The first inequality uses the triangle inequality and multiplicativity of the trace norm on tensor products. At each fixed $t>0$ in the stated range the dual norms are finite. The strict inequality therefore holds on a neighborhood of zero in all 15 coordinates simultaneously.

For every table in this neighborhood, $\rho_*+\Delta(v)$ gives a PPT realization. The bounds of Appendix~\ref{margins} ensure honest completion with the original protocol, while security in Sec.~\ref{security} is independent of the realization. Theorem~\ref{thm:fixed} supplies the fixed-setting obstruction. This proves Corollary~\ref{cor:stability}. The number $\pzero/100$ bounds a trace distance between states. The size of the neighborhood in probability space depends on the dual norms, and we assert no uniform size as $t\downarrow0$.

\begin{thebibliography}{99}
\rightskip=0pt plus 2em
\setlength{\itemsep}{0.8pt}\setlength{\parsep}{0pt}
\bibitem{ekert} A. K. Ekert, \href{https://doi.org/10.1103/PhysRevLett.67.661}{Phys. Rev. Lett. \textbf{67}, 661 (1991)}.
\bibitem{distil} M. Horodecki, P. Horodecki, and R. Horodecki, \href{https://doi.org/10.1103/PhysRevLett.80.5239}{Phys. Rev. Lett. \textbf{80}, 5239 (1998)}.
\bibitem{key} K. Horodecki, M. Horodecki, P. Horodecki, and J. Oppenheim, \href{https://doi.org/10.1103/PhysRevLett.94.160502}{Phys. Rev. Lett. \textbf{94}, 160502 (2005)}.
\bibitem{private} K. Horodecki, M. Horodecki, P. Horodecki, and J. Oppenheim, \href{https://doi.org/10.1109/TIT.2008.2009798}{IEEE Trans. Inf. Theory \textbf{55}, 1898 (2009)}.
\bibitem{pgr} J. Pauwels, N. Gisin, and R. Renner, \href{https://arxiv.org/abs/2607.25838v2}{arXiv:2607.25838v2 (2026)}.
\bibitem{brunner} N. Brunner, D. Cavalcanti, S. Pironio, V. Scarani, and S. Wehner, \href{https://doi.org/10.1103/RevModPhys.86.419}{Rev. Mod. Phys. \textbf{86}, 419 (2014)}.
\bibitem{ppt} A. Peres, \href{https://doi.org/10.1103/PhysRevLett.77.1413}{Phys. Rev. Lett. \textbf{77}, 1413 (1996)}.
\bibitem{peres99} A. Peres, \href{https://arxiv.org/abs/quant-ph/9807017}{Found. Phys. \textbf{29}, 589 (1999)}.
\bibitem{vb} T. V\'ertesi and N. Brunner, \href{https://doi.org/10.1038/ncomms6297}{Nat. Commun. \textbf{5}, 5297 (2014)}.
\bibitem{yo} S. Yu and C. H. Oh, \href{https://doi.org/10.1103/PhysRevA.95.032111}{Phys. Rev. A \textbf{95}, 032111 (2017)}, \href{https://arxiv.org/abs/1509.08991}{arXiv:1509.08991}.
\bibitem{acin} A. Ac\'in, N. Brunner, N. Gisin, S. Massar, S. Pironio, and V. Scarani, \href{https://doi.org/10.1103/PhysRevLett.98.230501}{Phys. Rev. Lett. \textbf{98}, 230501 (2007)}.
\bibitem{vaz} U. Vazirani and T. Vidick, \href{https://doi.org/10.1103/PhysRevLett.113.140501}{Phys. Rev. Lett. \textbf{113}, 140501 (2014)}.
\bibitem{review} I. W. Primaatmaja \emph{et al.}, \href{https://doi.org/10.22331/q-2023-03-02-932}{Quantum \textbf{7}, 932 (2023)}.
\bibitem{nadlinger} D. P. Nadlinger \emph{et al.}, \href{https://doi.org/10.1038/s41586-022-04941-5}{Nature \textbf{607}, 682 (2022)}.
\bibitem{af} R. Arnon-Friedman and F. Leditzky, \href{https://doi.org/10.1109/TIT.2021.3086505}{IEEE Trans. Inf. Theory \textbf{67}, 6606 (2021)}, \href{https://arxiv.org/pdf/2005.12325}{arXiv:2005.12325}.
\bibitem{upper} M. Christandl, R. Ferrara, and K. Horodecki, \href{https://doi.org/10.1103/PhysRevLett.126.160501}{Phys. Rev. Lett. \textbf{126}, 160501 (2021)}.
\bibitem{farkas} M. Farkas, M. Balanz\'o-Juand\'o, K. \L{}ukanowski, J. Ko\l{}ody\'nski, and A. Ac\'in, \href{https://doi.org/10.1103/PhysRevLett.127.050503}{Phys. Rev. Lett. \textbf{127}, 050503 (2021)}.
\bibitem{weakkey} L. Wooltorton, P. Brown, and R. Colbeck, \href{https://doi.org/10.1103/PhysRevLett.132.210802}{Phys. Rev. Lett. \textbf{132}, 210802 (2024)}.
\bibitem{nearby} M. Farkas, \href{https://doi.org/10.1103/PhysRevLett.132.210803}{Phys. Rev. Lett. \textbf{132}, 210803 (2024)}.
\bibitem{dice} R. Ramanathan, Y. Liu, and S. Pironio, \href{https://arxiv.org/abs/2408.03665v4}{arXiv:2408.03665v4 (2026)}.
\bibitem{allinputs} R. Ramanathan, Y. Liu, Y. Wu, and S. Pironio, \href{https://arxiv.org/abs/2509.08623}{arXiv:2509.08623 (2025)}.
\newpage
\bibitem{pironio} S. Pironio, \href{https://doi.org/10.1088/1751-8113/47/42/424020}{J. Phys. A \textbf{47}, 424020 (2014)}.
\bibitem{rahaman} R. Rahaman, M. G. Parker, P. Mironowicz, and M. Paw{\l}owski, \href{https://doi.org/10.1103/PhysRevA.92.062304}{Phys. Rev. A \textbf{92}, 062304 (2015)}.
\bibitem{random} R. Schwonnek \emph{et al.}, \href{https://doi.org/10.1038/s41467-021-23147-3}{Nat. Commun. \textbf{12}, 2880 (2021)}.
\bibitem{xu} F. Xu, Y.-Z. Zhang, Q. Zhang, and J.-W. Pan, \href{https://doi.org/10.1103/PhysRevLett.128.110506}{Phys. Rev. Lett. \textbf{128}, 110506 (2022)}.
\bibitem{dw} I. Devetak and A. Winter, \href{https://arxiv.org/abs/quant-ph/0306078}{Proc. R. Soc. A \textbf{461}, 207 (2005)}.
\bibitem{memory} J. Barrett, R. Colbeck, and A. Kent, \href{https://doi.org/10.1103/PhysRevLett.110.010503}{Phys. Rev. Lett. \textbf{110}, 010503 (2013)}.
\bibitem{postattack} M. Sandfuchs and R. Wolf, \href{https://arxiv.org/abs/2306.07364}{arXiv:2306.07364 (2023)}.
\bibitem{eat} F. Dupuis, O. Fawzi, and R. Renner, \href{https://doi.org/10.1007/s00220-020-03839-5}{Commun. Math. Phys. \textbf{379}, 867 (2020)}.
\bibitem{geat} T. Metger, O. Fawzi, D. Sutter, and R. Renner, \href{https://doi.org/10.1007/s00220-024-05121-4}{Commun. Math. Phys. \textbf{405}, 261 (2024)}.
\bibitem{leakage} A. Arqand, T. Metger, and E. Y.-Z. Tan, \href{https://arxiv.org/abs/2407.20396}{arXiv:2407.20396 (2024)}.
\bibitem{security} C. Portmann and R. Renner, \href{https://doi.org/10.1103/RevModPhys.94.025008}{Rev. Mod. Phys. \textbf{94}, 025008 (2022)}.
\bibitem{cw} J. L. Carter and M. N. Wegman, \href{https://doi.org/10.1016/0022-0000(79)90044-8}{J. Comput. Syst. Sci. \textbf{18}, 143 (1979)}.
\bibitem{tomamichel} M. Tomamichel, C. Schaffner, A. Smith, and R. Renner, \href{https://arxiv.org/abs/1002.2436}{IEEE Trans. Inf. Theory \textbf{57}, 5524 (2011)}.
\bibitem{kraus} B. Kraus, J. I. Cirac, S. Karnas, and M. Lewenstein, \href{https://doi.org/10.1103/PhysRevA.61.062302}{Phys. Rev. A \textbf{61}, 062302 (2000)}, \href{https://arxiv.org/abs/quant-ph/9912010}{arXiv:quant-ph/9912010}.
\bibitem{minagawa} S. Minagawa and R. Kunjwal, \href{https://arxiv.org/abs/2603.12024}{arXiv:2603.12024 (2026)}.
\bibitem{hjw} L. P. Hughston, R. Jozsa, and W. K. Wootters, \href{https://doi.org/10.1016/0375-9601(93)90880-9}{Phys. Lett. A \textbf{183}, 14 (1993)}.
\bibitem{mw} U. Maurer and S. Wolf, \href{https://doi.org/10.1109/18.748999}{IEEE Trans. Inf. Theory \textbf{45}, 499 (1999)}.
\bibitem{renyi} M. M\"uller-Lennert, F. Dupuis, O. Szehr, S. Fehr, and M. Tomamichel, \href{https://arxiv.org/abs/1306.3142}{J. Math. Phys. \textbf{54}, 122203 (2013)}.
\bibitem{beigi} S. Beigi, \href{https://arxiv.org/abs/1306.5920}{J. Math. Phys. \textbf{54}, 122202 (2013)}.
\bibitem{jensen} F. Hansen and G. K. Pedersen, \href{https://doi.org/10.1112/S0024609303002200}{Bull. Lond. Math. Soc. \textbf{35}, 553 (2003)}.
\bibitem{wc} M. N. Wegman and J. L. Carter, \href{https://doi.org/10.1016/0022-0000(81)90033-7}{J. Comput. Syst. Sci. \textbf{22}, 265 (1981)}.
\end{thebibliography}
\end{document}